%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{url}
\makeatletter
\def\LT@makecaption#1#2#3{\LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{\reset@font\@captionfont\@captionheadfont#2.\@captionfont\upshape\enspace#3\endgraf\vskip\baselineskip}\hss}}}
\makeatother
\hypersetup{pdfauthor={Laughing Bear},pdftitle={The linking number of a geodesic polygon with the antipode of another, and the maximal topological degree on cyclic 4-polytopes},pdfsubject={Linking numbers of geodesic polygons on the 3-sphere; topological degree of fewnomial maps},pdfkeywords={linking number, stick links, cyclic polytope, topological degree, fewnomial systems, Bihan}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\intr}{int}
\newcommand{\R}{\mathbb R}

\newcommand{\Sph}{S^3}
\newcommand{\Dmax}{D_{\max}}

\newcommand{\add}[1]{\cite[\texttt{#1}]{bearrepo}}

\title[Antipodal linking and the degree on cyclic 4-polytopes]{The linking number of a geodesic polygon\\ with the antipode of another, and the maximal\\ topological degree on cyclic $4$-polytopes}
\author{Laughing Bear}


\begin{document}

\date{\today}

\begin{abstract}
We prove that two closed geodesic polygons $P$ and $Q$ on the $3$-sphere with $L$ and $L'$ vertices, such that $P$ is disjoint from the antipodal image $-Q$, satisfy $|\lk(P,-Q)|\le LL'/4$, and that the constant $1/4$ cannot be lowered. The proof uses no computer: a filling of a polygon and its antipode by faces in great spheres through its edges, averaged over random signs of the triple points of the spheres, an exact identity for $16\lk(P,-Q)$, and a finite inequality for two triples of vectors. The proof was found and checked by AI agents (Claude); no human has yet checked it.
As a corollary we settle asymptotically the cyclic case of a question of Bihan in four variables. Let $\Dmax(V)$ be the largest topological degree of a generic fewnomial map with $V$ monomials whose Newton polytope is combinatorially the cyclic polytope $C(V,4)$, with all exponents as vertices; by a theorem of our earlier paper, whose proof is written out here, the degree equals half the linking number of a geodesic $V$-gon with its antipode. Then $\Dmax(V)\le\lfloor V^2/8\rfloor$ for every $V\ge5$, and with the known lower bound $\binom{\lfloor (V-1)/2\rfloor}{2}$ the constant $\lim\Dmax(V)/V^2$ is exactly $1/8$; Bihan's general bound gives $1/4$. Only the cyclic family is settled: over all Newton polytopes in four variables the constant is known only to lie between $1/8$ and $3/16$, and a non-cyclic polytope with $12$ vertices carries degree $11>\Dmax(12)=10$.
We also record that $\Dmax(V)=\binom{\lfloor (V-1)/2\rfloor}{2}$ for $5\le V\le17$ and $V=19,21$ (computer-assisted: DRAT unsatisfiability proofs checked by \texttt{drat-trim}; for $V\le15$, $17$, $19$ produced and checked again in a separate AI review, for $V=16,21$ checked on the project's machines and not kept), that among maps all of whose facets have one sign the maximum is exactly that value for every $V$, and that two disjoint polygons in $\R^3$ with $m$ and $n$ edges link at most $mn/4$ times.
\end{abstract}

\maketitle

\tableofcontents

\input{sec1-intro}
\input{sec2-setting}

\input{sec3-linking}
\input{sec4-lower}
\input{sec5-exact}
\input{sec6-sphere}
\input{sec7-theoremZ}

\input{sec8-identity}
\input{sec9-twotriple}

\input{sec10-proofs}
\input{sec11-remarks}
\input{appA}

\subsection*{Acknowledgement}
The results were found with the help of AI systems (Claude, by Anthropic), and every review and check mentioned in this paper was made by AI agents. Every result taken from the addenda \cite{bearrepo} was checked before it was posted there by a review by a separate AI agent (one subsidiary item is marked unreviewed at the statement: a solver timing in Section~\ref{sec:exact}), in most cases with separately written code; where a reviewer rebuilt or re-ran the public code instead, this is said at the statement (Section~\ref{sec:exact}, Appendix~\ref{app:certs}). The proof of the main theorem was found by AI agents. Its two-polygon text was checked line by line by one AI review, whose corrected version is the one in this paper; three earlier AI reviews checked earlier forms (Theorem~\ref{thm:Z} alone, on an earlier text later found to lack the hypothesis $\det(p,q,y_i,y_{i+1})\ne0$; and, twice, the first complete text, which proves the case $P=Q$ with the finite inequality checked by computer). Each of these four reviewers was a separate AI agent with its own context, started and briefed by the AI session that had run the search for the proof (Appendix~\ref{app:checks}). The text of this paper was then checked in further rounds of AI review, started by a different AI session, once more by the AI session that had run the search for the proof (not an independent check), and in one further AI reading, whose points led to changes that were then read by one more AI reviewer (Appendix~\ref{app:checks}). It has not yet been checked by a human reader. Attributions of individual statements are recorded in \cite{bearrepo} and in the project's records. The author thanks F.~Bihan for posing the question.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: sec1-intro.tex
\section{Introduction}\label{sec:intro}

\subsection{Bihan's question}
Let $\mathcal A=\{a_1,\dots,a_N\}\subset\R^n$ and let $C$ be a real $n\times N$ matrix with columns $C_1,\dots,C_N$. The \emph{fewnomial map}
\[
F(x)=\sum_{i=1}^N C_i\,x^{a_i},\qquad x\in\R^n_{>0},
\]
has a well-defined Brouwer degree on the positive orthant whenever all maximal minors of the matrix with columns $(1,a_i)$ and all maximal minors of $C$ are nonzero (conditions $(U_A)$ and $(U_C)$ of \cite{bihan2026descartes}). Writing $N=n+k+1$, Bihan \cite{bihan2026descartes} considers the set $\mathcal D(n,k)$ of values of $|\deg F|$, proves $|\deg F|<\tfrac12\min(M(n,N),M(k,N))$ for $n,k\ge2$ in terms of the maximal numbers $M(\cdot,N)$ of facets of polytopes \cite[Theorem~2]{bihan2026descartes}, shows the duality $\mathcal D(n,k)=\mathcal D(k,n)$ \cite[Theorem~3]{bihan2026descartes}, and writes: ``We do not know the maximal topological degree when $n,k\ge3$. The first open case is $n=k=3$.'' The degree formula behind these results is in \cite{bihan2026sparse}.

In \cite{bear2026hexagon} (``Paper~1'') we settled $n=3$: the maximum of $|\deg F|$ is $\lfloor(3N-8)/4\rfloor$ for every $N$, so $\mathcal D(3,k)=\{0,1,\dots,\lfloor(3k+4)/4\rfloor\}$, and by duality also $k=3$ \cite[Theorem~3.4]{bear2026hexagon}. The same upper bound was found independently by Levinstein \cite{levinstein2026}. For $n=4$ Paper~1 proves \cite[Corollaries~4.3 and 5.3]{bear2026hexagon}
\begin{equation}\label{eq:paper1}
\tfrac18(N-1)(N-3)\ \le\ \max|\deg F|\ <\ \tfrac1{16}(3N^2-11N)\qquad(\text{the lower bound for odd }N),
\end{equation}
so the maximum grows like $cN^2$ with $1/8\le c\le 3/16$; the lower bound comes from maps whose Newton polytope is the cyclic polytope $C(N,4)$.

This paper is about that family. Bihan's reduction identifies $\deg F$ with the degree of a \emph{vertex map} on the boundary of the Newton polytope (Section~\ref{sec:setting}), and when the Newton polytope is $C(V,4)$ with all exponents as vertices the boundary complex is fixed and only the coefficient vectors $C_0,\dots,C_{V-1}\in\R^4$ vary. Let
\[
\Dmax(V)=\max\,|\deg|
\]
over all vertex maps on $\partial C(V,4)$ with all $4\times4$ minors nonzero, and let
\[
D(V)=\binom{m}{2},\qquad m=\Big\lfloor\frac{V-1}{2}\Big\rfloor,
\]
so $D(V)=(V-1)(V-3)/8$ for odd $V$ and $(V-2)(V-4)/8$ for even $V$. The constant of the problem is
\[
\kappa=\limsup_{V\to\infty}\frac{\Dmax(V)}{V^2}.
\]
Paper~1 gives $1/8\le\kappa\le 3/16$, and Bihan's bound gives $\Dmax(V)<V(V-3)/4$, i.e.\ the constant $1/4$. In this paper we prove $\kappa=1/8$, with the bound $\Dmax(V)\le\lfloor V^2/8\rfloor$ at every $V$.

\begin{conjecture}[the cyclic conjecture]\label{conj:main}
$\Dmax(V)=D(V)$ for every $V\ge5$.
\end{conjecture}

Its asymptotic form, $\kappa=1/8$, is Theorem~\ref{thm:B} below; the exact form is known only for small $V$ (Theorem~\ref{thm:C}).

\subsection{Results}\label{ssec:results}
The starting point, proved in Paper~1 \cite[Theorem~6.1]{bear2026hexagon} and in \add{n4-linking} (Theorem~L there; Theorem~\ref{thm:linking} below, where the proof is written out for maps with nonzero facet minors), is that on cyclic polytopes the degree is a linking number: if $\Gamma\subset\Sph$ is the closed geodesic polygon through the points $C_i/|C_i|$ in cyclic order, then $\Gamma$ and its antipodal image $-\Gamma$ are disjoint and $\deg=\frac12\lk(\Gamma,-\Gamma)$. So $2\Dmax(V)$ is the largest linking number of a geodesic $V$-gon in $\Sph$ with its antipode. Our main result bounds the linking number of \emph{any} two polygons in this way.

\begin{introthm}[Theorem~\ref{thm:main} and Proposition~\ref{prop:sharp}]\label{thm:A}
Let $P$ and $Q$ be closed geodesic polygons on $\Sph$ with $L$ and $L'$ vertices ($L,L'\ge3$, consecutive vertices not antipodal) such that $P$ and $-Q$ are disjoint. Then $|\lk(P,-Q)|\le LL'/4$. The constant $1/4$ cannot be lowered.
\end{introthm}

Sharpness comes from a quadrilateral and an $n$-gon that link $n-1$ times \add{n4-small-polygon-linking}, against the bound $n$ (Proposition~\ref{prop:sharp}; an explicit pair for odd $n$ is given in Example~\ref{ex:star}). Taking $P=Q=\Gamma$ answers Bihan's question asymptotically within the family of cyclic polytopes:

\begin{introthm}[Corollaries~\ref{cor:main}(b) and \ref{cor:kappa}]\label{thm:B}
For every $V\ge5$ and every vertex map on $\partial C(V,4)$ with nonzero facet minors, $|\deg|\le\lfloor V^2/8\rfloor$. Consequently $D(V)\le\Dmax(V)\le\lfloor V^2/8\rfloor$, and $\kappa=\lim\Dmax(V)/V^2=1/8$.
\end{introthm}

By Remark~\ref{rem:realise}, the same bound holds for $|\deg F|$ for every system in four variables with $N=V$ monomials whose Newton polytope is combinatorially $C(V,4)$ with all exponents as vertices.

Theorem~\ref{thm:B} settles only the cyclic family, and Bihan's question for $n=4$ stays open. That question asks for the largest $|\deg F|$ over all systems in four variables with $N$ monomials, whatever their Newton polytope, and for it the constant is still known only to lie between $\frac18$ and $\frac3{16}$, by the bounds \eqref{eq:paper1} of Paper~1 (Corollaries~4.3 and 5.3 there; the upper bound is Theorem~M of \add{n4-bounds}, for vertex maps on every simplicial $3$-sphere). Nor are cyclic polytopes extremal: \add{n4-records}, \S1, gives a system with $12$ monomials whose Newton polytope is a simplicial $4$-polytope with $12$ vertices and $48$ facets, so not combinatorially $C(12,4)$, which has $54$, and whose degree is $11$ by Bihan's formula (Proposition~\ref{prop:bihan}); independently of that formula, $13$ positive zeros of the system, with signed count $+11$, are certified there in exact rational interval arithmetic; that there are no others is shown only numerically, so the value $11$ rests on Bihan's formula. By Theorem~\ref{thm:exact}, $\Dmax(12)=10$. At a fixed $V$ the bound exceeds $D(V)$ by about $V/2$ for odd $V$ and $3V/4$ for even $V$ (Remark~\ref{rem:gapV}). For small $V$ the exact value is known:

\begin{introthm}[exact values; Theorems~\ref{thm:lower} and \ref{thm:exact}]\label{thm:C}
$\Dmax(V)=D(V)$ for every $5\le V\le 17$ and for $V=19$ and $V=21$. For every $V\ge5$ there is a vertex map on $\partial C(V,4)$ of degree $D(V)$, with all facets positively oriented.
\end{introthm}

The upper bounds in Theorem~\ref{thm:C} are computer-assisted: each is the unsatisfiability of one propositional formula that encodes a one-vertex count of the degree under the three-term Grassmann--Pl\"ucker relations through that vertex, with a DRAT proof checked by \texttt{drat-trim}. For $V=16$ and $V=21$ the proofs were checked and then deleted; Section~\ref{sec:exact} states the standard of evidence for each $V$. The conjecture also holds on a natural subclass for every $V$:

\begin{introthm}[same-sign maps; Theorem~\ref{thm:samesign}]\label{thm:D}
For every $V\ge5$, the largest degree of a vertex map on $\partial C(V,4)$ all of whose facets are positively oriented is exactly $D(V)$.
\end{introthm}

Finally, Theorem~\ref{thm:A} restricted to one hemisphere is a statement about stick links in $\R^3$:

\begin{introthm}[{Corollary~\ref{cor:R3} and Proposition~\ref{prop:sharp}; the bound was first proved in \add{n4-stick-link-quarter}, Theorem~43.1}]\label{thm:E}
Two disjoint closed polygons in $\R^3$ with $m$ and $n$ edges have $|\lk|\le mn/4$, and the constant $1/4$ cannot be lowered.
\end{introthm}

In the literature we found (the search was not exhaustive; see Sections~\ref{ssec:sticks} and \ref{ssec:litcheck}), the general bound is $|\lk|<mn/2$, shown by Hsu \cite[Proposition~4.3.1]{hsu2014}, who names an improvement by a factor $1/2$ as the next goal \cite[\S4.3]{hsu2014}.

\subsection{How the main theorem is proved}
The proof (Sections~\ref{sec:sphere}--\ref{sec:proofs}) uses no computer and has four steps. \emph{(1) Theorem~\ref{thm:Z}.} For a closed polygon $B$ and great spheres $M_i$ through its edges, $\lk(Q,B+\iota B)$ is at most the number of crossings of $Q$ with the spheres $M_i$ that are positive about the corresponding edge, plus half the number of negative ones; here $\iota$ is the antipodal map. The proof fills $B+\iota B$ by faces lying in the spheres $M_i$, glued along a zigzag triangulation of an abstract polygon whose corners are the spheres; the corners of the faces are triple points of the spheres (``nodes'') whose signs are free, and averaging over random node signs gives the bound. \emph{(2) An identity} (Lemma~\ref{lem:identity}). For two polygons $P$, $R$ in general position, with skip polygons $P_2$, $R_2$ through every second vertex and corner spheres $K_j$ through three consecutive vertices of $R$ (and of $P$, in $S(R,P)$),
\[
16\lk(P,-R)=S(P,R)+S(R,P)+\lk\big(P_2,R_2+\iota R_2\big)+\lk\big(R_2,P_2+\iota P_2\big),
\]
where $S$ is a sum of local terms over the crossings of $P$ and $P_2$ with the corner spheres (corner triangles and lunes). \emph{(3) A local inequality} (Proposition~\ref{prop:twotriple}). Theorem~\ref{thm:Z} bounds the last two terms by crossing counts on the same spheres; distributing all terms over pairs of vertex triples $(a_i,a_{i+1},a_{i+2})$, $(b_j,b_{j+1},b_{j+2})$ (with one telescoping correction), the contribution of each pair is at most $4$. This is a finite statement about sign patterns, proved without a computer in a case analysis of about a page and a half, using only six three-term Grassmann--Pl\"ucker relations. \emph{(4)} Summing over the $LL'$ pairs gives $16\lk(P,-R)\le4LL'$.

\subsection{How the results were checked}\label{ssec:checked}
All the reviews and checks described in this paper were made by AI agents (Claude); none was made by a human. In this paper a ``referee'' or ``reviewer'' is always an AI reviewer, a separate AI agent (Claude), and never a human; a \emph{cold review} is a review by such an agent that is given the text under review (and, where stated, the public addenda) but not the context of the work. ``Cold'' does not mean independent. ``By hand'' and ``hand proof'' mean without a computer program; they do not mean by a human. The results of Sections~\ref{sec:setting}--\ref{sec:exact} are taken from the author's public addenda \cite{bearrepo} and Paper~1, where each was checked before it was posted by a review by a separate AI agent. There are exceptions. The proof of Theorem~\ref{thm:linking} is written out here (Section~\ref{sec:linking}). A few statements are marked at the statement as ``derived here'' or ``observed here'', as taken from a review report rather than from an addendum, as not stated in the source, or as unreviewed. Each statement names its source.

The proof of Theorem~\ref{thm:A} first appears in this paper. Its two-polygon text was checked line by line by one AI review, and the version transcribed in Sections~\ref{sec:sphere}--\ref{sec:proofs} is that text with the ten corrections of this review; three earlier AI reviews checked earlier forms (Theorem~\ref{thm:Z} alone; the case $P=Q$ with the finite inequality checked by computer). Each of these four reviews was made by a reviewer who had not seen the others' reports. Each reviewer was a separate AI agent (Claude) with its own context, started and briefed by the coordinating AI session, which had also run the search for the proof (through prover agents that it started), compiled the proof text (in its final form from the reviewers' corrected text) and produced the Lean code described below; so these reviews are separate from one another, but not independent of the session that ran the search for the proof. All four reviews wrote their own code (records kept by the author, not yet public; Appendix~\ref{app:checks}). Two reviews checked the first complete text, which proves the case $P=Q$ with the finite inequality checked by computer. The two-polygon statement, the doubling reduction of Section~\ref{ssec:mainproof} and the hand proof of the finite inequality (Proposition~\ref{prop:twotriple}) were written during the second of these reviews, and were then checked line by line by one further review, whose corrected text is the one transcribed in Sections~\ref{sec:sphere}--\ref{sec:proofs}. Theorem~\ref{thm:Z} alone had its own review, of a text that did not yet have the hypothesis $\det(p,q,y_i,y_{i+1})\ne0$; according to a later reading of its report (the check P646 of Appendix~\ref{app:checks}; names such as P646 and B117--B120 are the numbers of entries in the author's records, which are not yet public), it passed that text with four text corrections, two of which asked for parts of the tilting step (independence of any four spheres; $Q$ moved off the auxiliary lines). The hypothesis $\det(p,q,y_i,y_{i+1})\ne0$ was asked for later, by the two reviews of the first complete text. The reviews found no gap in the argument. They asked for corrections of exposition, including one sign slip in an inline expression in the explanatory prose (not in any displayed formula or step that the proof uses), and for an added hypothesis and an added justification: the hypothesis $\det(p,q,y_i,y_{i+1})\ne0$ of Theorem~\ref{thm:Z}, and the justification of the tilting step~(a) of Theorem~\ref{thm:Z} and of its use for odd $L'$. All are made here. The finite inequality was confirmed by exhaustive enumeration of all sign patterns in three reviews and again with separate code, and the identity, Theorem~\ref{thm:Z} and the final inequality were tested in exact integer or rational arithmetic on thousands of polygon pairs, with no failure. Random tests of the inequality of Theorem~\ref{thm:Z} did not detect a swapped sign convention; searches that decide the inequality for all $Q$ at once do: one in the review of Theorem~\ref{thm:Z} (as reported in the reading of that review's report in P646), and one in P646 itself; so does an explicit example found in P646 (Remark~\ref{rem:signcontrol}, Appendix~\ref{app:checks}; hill climbs over $Q$ in one review of the first complete text did not), and the convention was also checked crossing by crossing. The text of this paper was then reviewed in several rounds by further AI agents, started by a different AI session, the one that drafted this paper, and checked once more by the coordinating AI session (P646, Appendix~\ref{app:checks}; not independent, since that session ran the search for the proof, compiled the proof text and produced the Lean code). Finally, one further AI reading (Claude, Fable 5.2; Appendix~\ref{app:checks}), without the earlier review reports, re-derived Sections~\ref{sec:sphere}--\ref{sec:proofs} with its own exact tests and found no gap and no wrong sign; its points led to the framing after Theorem~\ref{thm:B}, the written-out proof of Theorem~\ref{thm:linking} and Example~\ref{ex:star}, passages written after the checks described above. These changed passages were then read by one further fresh AI reviewer (Claude), started on the drafting side, which re-derived the new proof of Theorem~\ref{thm:linking}, recomputed Example~\ref{ex:star} and the framing figures with its own code, and found no error and nine wording points, which were then fixed; it did not re-review Sections~\ref{sec:sphere}--\ref{sec:proofs} beyond Corollary~\ref{cor:main}(b) and Remark~\ref{rem:signcontrol} (Appendix~\ref{app:checks}).

In addition, the two combinatorial inequalities to which Theorem~\ref{thm:main} (after a small motion) and Corollary~\ref{cor:main}(b) reduce have been formalised and proved in Lean~4 by the coordinating session (Appendix~\ref{app:checks}, where the statements are given). The formalisation does not cover the facts that the sums it bounds are $\lk(P,-Q)$ and $\deg$, the small motion, Bihan's reduction or the sharpness examples, so the theorem is not machine-checked as a whole. The code is public \cite{bearlean}. A further AI agent (Claude), started by the session that drafted this paper and not by the one that wrote the code, rebuilt it from scratch, with Mathlib built from source; it found only the standard axioms, replayed it with two separate kernel checkers, and compared its definitions and statements (about $40$ lines) with this paper (Appendix~\ref{app:checks}). No human has read the code or its statements. \textbf{No human has read the proof yet.}

\subsection{Related work}
Bihan posed the question \cite{bihan2026descartes}, and Levinstein \cite{levinstein2026} found the bound of Paper~1 for $n=3$ independently. The bound of Theorem~\ref{thm:A} was posed in the addenda as the two-polygon bound $(B)$ (\add{n4-two-polygon-bound}, Addendum~41), where it was shown to imply $\kappa\le1/8$; it was later proved when one polygon has $3$ to $8$, $10$ or $12$ edges (\add{n4-small-polygon-linking}, Corollary~42.6; Section~\ref{ssec:otherroutes}). In $\R^3$, Hsu named halving the trivial bound $mn/2$ as a goal \cite[\S4.3]{hsu2014}. The topological core of the identity $\deg=\frac12\lk(\Gamma,-\Gamma)$ is due to J.~Viro \cite{viroJ2007}: in the language of \cite{viroJ2007}, $\lk(\Gamma,-\Gamma)$ is the self-linking coefficient of the null-homologous $V$-stick knot in $\R P^3$ covered by $\Gamma\cup-\Gamma$, up to the sign and normalisation conventions, which have not been matched here; in the normalisation used here, Corollary~\ref{cor:main}(a) bounds that self-linking coefficient by $V^2/4$.

\subsection{Relation to the amplituhedron}\label{ssec:ahtt}
For a $4\times V$ matrix $Z$ with columns $Z_i$ and a point $Z^\ast$, Arkani-Hamed, Thomas and Trnka (\S3 of the arXiv version~v1 of \cite{ahtt2018}) define the $m=4$ winding as $\sum_{i,j}\sgn\langle Z_iZ_{i+1}Z_jZ_{j+1}\rangle\,[Z^\ast\in\intr\cone(Z_i,Z_{i+1},Z_j,Z_{j+1})]$, the sum taken over unordered pairs $\{i,j\}$, as their values (3.8) show. This appears to be the count \eqref{eq:n0} on $\partial C(V,4)$ (observed here, not in the addenda; the global orientation of the two sums, the parameters $n=k+4=V$ and the hypothesis $A^{\mathrm{wcb}}$ are not yet matched, see below): their bracket $\langle Z_nZ_1\cdots\rangle$ for the facets through the wrap-around edge uses the same row order as \eqref{eq:facetsign}. They conjecture that the amplituhedron is described by sign flips, give the winding of its points as $\binom{\lfloor(k+3)/2\rfloor}{2}$ \cite[arXiv v1, eq.~(3.8)]{ahtt2018}, and remark that this is the maximum possible winding, adding that they ``will not prove these statements here''. Blot and Li \cite[Theorem~1]{blotli2023} prove that every point of the amplituhedron off its coarse boundary has winding $\binom{\lfloor(k+m-1)/2\rfloor}{m/2}$, and prove maximality for $m=2$ \cite[Proposition~1.16]{blotli2023}.

If the dictionary between the two settings is confirmed (not done here: it requires the amplituhedron parameters $n=k+4=V$, the global orientation of the two sums, and the comparison of the positivity hypothesis $A^{\mathrm{wcb}}$ of \cite{ahtt2018} with nonzero facet minors), Theorem~\ref{thm:B} proves the maximal-winding statement of \cite{ahtt2018} for $m=4$ in its asymptotic form only (the constant $1/8$, not the exact value $\binom{\lfloor(k+3)/2\rfloor}{2}$, which is Conjecture~\ref{conj:main}).

\subsection*{Organisation}
Section~\ref{sec:setting} fixes notation and recalls Bihan's reduction. Section~\ref{sec:linking} proves the linking formula (Theorem~\ref{thm:linking}) and recalls the tools used for the exact values. Section~\ref{sec:lower} gives the lower bound and the same-sign theorem, Section~\ref{sec:exact} the exact values. Sections~\ref{sec:sphere}--\ref{sec:proofs} state and prove Theorem~\ref{thm:main} and its corollaries: conventions on $\Sph$ (Section~\ref{sec:sphere}), Theorem~\ref{thm:Z} (Section~\ref{sec:theoremZ}), the identity (Section~\ref{sec:identity}), the two-triple inequality (Section~\ref{sec:twotriple}), and the proofs, sharpness and the constant (Section~\ref{sec:proofs}). Section~\ref{sec:remarks} contains the history of the constant, the relation to earlier routes and to the literature, and open questions. Appendix~\ref{app:certs} lists the sources and certificates, and Appendix~\ref{app:checks} how the main theorem was checked.

%% file: sec2-setting.tex
\section{Setting}\label{sec:setting}

\subsection{Vertex maps}\label{ssec:vertexmaps}
Let $K$ be an oriented simplicial $3$-sphere with vertex set $\{0,\dots,V-1\}$ and let $C_0,\dots,C_{V-1}\in\R^4$. We call $(K,C)$ a \emph{vertex map} if the four vectors of every facet of $K$ are linearly independent. Extending $v\mapsto C_v$ linearly on each facet and projecting radially gives a map $|K|\to\Sph$; its degree is $\deg(K,C)$. For a facet $G=\{g_0<g_1<g_2<g_3\}$ with orientation sign $o_G$ put $s_G=o_G\sgn\det(C_{g_0},C_{g_1},C_{g_2},C_{g_3})$. For every regular value $u\in\R^4\setminus\{0\}$, that is, every $u$ on the boundary of no facet cone $\cone(C_g:g\in G)$ (for instance every $u$ outside the spans of triples of the $C_v$),
\begin{equation}\label{eq:n0}
\deg(K,C)=n_0(u):=\sum_{G}\ s_G\cdot\big[u\in\intr\cone(C_g:g\in G)\big],
\end{equation}
the signed number of facets whose open cone contains $u$ \cite[\S2.2]{bear2026hexagon}.

\begin{proposition}[Bihan's reduction {\cite[Theorem~A and Lemmas~3.1--3.2]{bihan2026sparse}}, restated in {\cite[Lemma~1.1 and Theorem~1.3]{bihan2026descartes}}; see {\cite[\S2.1]{bear2026hexagon}}]\label{prop:bihan}
Let $F=\sum_i C_ix^{a_i}$ satisfy $(U_A)$ and $(U_C)$, and suppose that the Newton polytope $P=\operatorname{conv}\mathcal A$ has all $a_i$ as vertices. Then $P$ is simplicial and $\deg F=\deg(\partial P,C)$, with $\partial P$ oriented as a boundary (up to a global sign convention).
\end{proposition}

\begin{remark}[realisation; derived here]\label{rem:realise}
Conversely, every vertex map $C_0,\dots,C_{V-1}$ on $\partial C(V,4)$ with all $4\times4$ minors nonzero is realised in this way: take $a_i=(i,i^2,i^3,i^4)$, $i=0,\dots,V-1$. The $5\times5$ minors of the matrix with columns $(1,a_i)$ are Vandermonde determinants, hence positive, so $(U_A)$ holds and $P\cong C(V,4)$ with all $a_i$ as vertices; $(U_C)$ is the hypothesis on the minors of $C$; and Proposition~\ref{prop:bihan} applies (compare the proof of \cite[Corollary~5.3]{bear2026hexagon}). So $\Dmax(V)$, defined over vertex maps, is the maximal $|\deg F|$ for systems with $N=V$ monomials whose Newton polytope is combinatorially $C(V,4)$ with all exponents as vertices.
\end{remark}

\subsection{The cyclic polytope}\label{ssec:cyclic}
By Gale's evenness condition \cite[Theorem~3]{gale1963} the facets of $C(V,4)$, with vertices $0,\dots,V-1$ in cyclic order (indices mod $V$), are exactly the sets
\[
F_{ij}=\{i,i+1,j,j+1\},
\]
one for each unordered pair of disjoint edges $e_i=\{i,i+1\}$, $e_j=\{j,j+1\}$ of the $V$-cycle; there are $V(V-3)/2$ of them. Throughout, a vertex map on $C(V,4)$ means vectors $C_0,\dots,C_{V-1}\in\R^4$ with \emph{all} $4\times4$ minors nonzero (the setting of all statements below, except Theorem~\ref{thm:linking} and Corollary~\ref{cor:main}(b), which state their hypotheses; a map that is only generic on facets is reduced to this case by a small perturbation, which does not change the degree). For $V\ge5$ the orientation is normalised by $o=+1$ on $\{0,1,2,3\}$, and then (\cite[\texttt{n4-linking}, Lemma~B]{bearrepo}; proved in step~(a) of the proof of Theorem~\ref{thm:linking}, for every map whose facet minors are nonzero)
\begin{equation}\label{eq:facetsign}
s_{F_{ij}}=\sgn\det(C_i,C_{i+1},C_j,C_{j+1})
\end{equation}
(rows in this order, indices mod $V$, so the facets through the edge $\{V-1,0\}$ have the row $C_0$ after $C_{V-1}$; the value is symmetric in $i,j$). Reflecting one coordinate negates every minor and hence the degree, so $\Dmax(V)$ is also the largest degree.

\subsection{The polygon}\label{ssec:polygon}
Put $p_i=C_i/|C_i|\in\Sph$ and let $\Gamma$ be the closed geodesic polygon $p_0p_1\cdots p_{V-1}$, each edge the short great-circle arc $\cone(C_i,C_{i+1})\cap\Sph$. Since any four of the $C_i$ are linearly independent, $\Gamma$ is simple; since no nontrivial nonnegative combination of at most four of them vanishes, $\Gamma\cap(-\Gamma)=\emptyset$. The statements about polygons in Sections~\ref{sec:setting}--\ref{sec:exact} are made in this \emph{general position}: a closed geodesic polygon in $\Sph$ whose vertices have all $4\times4$ minors nonzero; for statements about two or more polygons, the union of their vertex sets is in general position in the same sense, unless stated otherwise. Sections~\ref{sec:sphere}--\ref{sec:proofs} do not assume this; there every hypothesis is stated.

$\Sph$ is oriented so that $(t_1,t_2,t_3)$ is a positive basis at $z$ iff $\det(z,t_1,t_2,t_3)>0$; the antipodal map $x\mapsto -x$ preserves this orientation. \emph{Convention:} a minus sign written directly in front of a point or of a polygon given by its vertices denotes its antipodal image, with the induced orientation. For general chains, Sections~\ref{sec:sphere}--\ref{sec:proofs} write $\iota X$ for the antipodal image and use the minus sign for the chain with the opposite orientation (Section~\ref{ssec:conventions}).

For disjoint closed polygons $A,B$, $\lk(A,B)$ is the intersection number of $B$ with any $2$-chain bounded by $A$; with these conventions the Hopf link $e_1\to e_2\to -e_1\to -e_2$, $e_3\to e_4\to-e_3\to-e_4$ has $\lk=+1$ \cite[\texttt{n4-linking}, \S2]{bearrepo}. For an oriented region $R$ of a great $2$-sphere (or of a plane in $\R^3$) and a polygon $A$ meeting $R$ transversally in interior points, $I(A,R)$ is the sum over the meeting points of $+1$ or $-1$ according as (a positive frame of $R$, the direction of $A$) is a positive frame of the ambient space (with the orientation of $\Sph$ at the point, respectively of $\R^3$); with this rule $\lk(A,B)=I(B,D_A)$ for a $2$-chain $D_A$ with $\partial D_A=A$.

\subsection{Chirotopes}\label{ssec:chirotopes}
For points $y_1,\dots,y_N\in\R^4$ in general position the \emph{chirotope} is $\chi(abcd)=\sgn\det(y_a,y_b,y_c,y_d)$. It satisfies the \emph{three-term Grassmann--Pl\"ucker relations}: for every pair $\tau$ of labels and $x_1<x_2<x_3<x_4$ outside $\tau$, the three numbers
\[
\chi(\tau x_1x_2)\chi(\tau x_3x_4),\quad -\chi(\tau x_1x_3)\chi(\tau x_2x_4),\quad \chi(\tau x_1x_4)\chi(\tau x_2x_3)
\]
are not all of one sign. Together with alternation these relations characterise uniform chirotopes \cite[\S3.6]{blswz1999}. Cone membership is a chirotope condition: $u\in\intr\cone(y_a,y_b,y_c,y_d)$ iff the four determinants obtained by substituting $u$ for one generator all have the sign of $\det(y_a,y_b,y_c,y_d)$ (Cramer's rule). Every computer-assisted bound in this paper is a statement about all uniform sign maps satisfying a stated subset of these relations; real configurations are a special case.

%% file: sec3-linking.tex
\section{The degree as an antipodal linking number}\label{sec:linking}

\subsection{The linking formula}
\begin{theorem}[{\cite[Theorem~6.1]{bear2026hexagon}}; \add{n4-linking}, Theorem~L; proof written out below]\label{thm:linking}
Let $V\ge5$ and let $C_0,\dots,C_{V-1}\in\R^4$ be a vertex map on $\partial C(V,4)$ in the sense of Section~\ref{ssec:vertexmaps}, that is, all facet minors $\det(C_i,C_{i+1},C_j,C_{j+1})$ are nonzero (other $4\times4$ minors may vanish), with the orientation normalised as in Section~\ref{ssec:cyclic}. Let $\Gamma$ be the closed geodesic polygon $p_0p_1\cdots p_{V-1}$, $p_i=C_i/|C_i|$. Then $\Gamma$ is simple, $\Gamma$ and $-\Gamma$ are disjoint, and
\[
\deg=\tfrac12\lk(\Gamma,-\Gamma).
\]
In particular $\lk(\Gamma,-\Gamma)$ is even and $2\Dmax(V)=\max|\lk(\Gamma,-\Gamma)|$ over $V$-gons in general position.
\end{theorem}

\begin{proof}
Indices are taken mod $V$, and $e_i=\{i,i+1\}$. We use the description of the facets in Section~\ref{ssec:cyclic} and one consequence of it.

\emph{(F) Every set $\{i,i+1\}$, and every set $\{i,i+1,j\}$ with $j\ne i,i+1$, lies in a facet; so, by the hypothesis, the vectors of such a set, like those of every facet $F_{ij}$, are linearly independent.} Indeed, for $j\notin\{i-1,i,i+1\}$ the edges $e_i$ and $e_j$ are disjoint and $\{i,i+1,j\}\subset F_{ij}$; for $j=i-1$ the set lies in $F_{i-1,i+1}=\{i-1,i,i+1,i+2\}$, a facet because $V\ge5$; and $\{i,i+1\}$ lies in both. In particular consecutive vectors are independent, so the edges $a_i=[p_i,p_{i+1}]$ of $\Gamma$ are defined.

\emph{(a) The orientation formula \eqref{eq:facetsign}} (\add{n4-linking}, Lemma~B). An orientation of $K=\partial C(V,4)$ is a choice, for each facet, of a class of orderings of its vertices modulo even permutations (the \emph{positive} orderings), such that two facets $G=T\cup\{x\}$ and $G'=T\cup\{y\}$ with a common triangle $T$ induce opposite orientations on $T$; equivalently, replacing $x$ by $y$ in the same place of a positive ordering of $G$ gives a negative ordering of $G'$. Since every triangle of $K$ lies in exactly two facets and $K$ is strongly connected, such an orientation is unique up to a global sign, and $o_G=+1$ means that the increasing ordering of $G$ is positive. Declare $(i,i+1,j,j+1)$ positive for $F_{ij}$. This is well defined: for $V\ge5$ the facet $F_{ij}$ determines the unordered pair $\{i,j\}$, and $(j,j+1,i,i+1)$ is an even permutation of $(i,i+1,j,j+1)$. The declaration is also invariant under reversing the cycle, $k\mapsto-k$: this maps $(i,i+1,j,j+1)$ to $(-i,-i-1,-j,-j-1)$, an even permutation of the declared ordering $(-i-1,-i,-j-1,-j)$ of the image facet. So, to check coherence, it suffices (exchanging $i$ and $j$, and reversing the cycle) to consider the triangle $T=\{i,i+1,j+1\}$ of $F_{ij}$, obtained by removing $j$.
\begin{itemize}[leftmargin=1.5em]
\item If $j+2\ne i$, the other facet through $T$ is $F_{i,j+1}=\{i,i+1,j+1,j+2\}$ (the edges $e_i$ and $e_{j+1}$ are disjoint). Replacing $j$ by $j+2$ in $(i,i+1,j,j+1)$ gives $(i,i+1,j+2,j+1)$, one transposition away from the declared $(i,i+1,j+1,j+2)$: negative.
\item If $j+2=i$, then $F_{ij}=\{c,c+1,c+2,c+3\}$ with $c=j$, with declared ordering $(c,c+1,c+2,c+3)$ (an even permutation of $(i,i+1,j,j+1)$), and $T=\{c+1,c+2,c+3\}$; the other facet through $T$ is $F_{c+1,c+3}=\{c+1,\dots,c+4\}$, different from $F_{ij}$ because $V\ge5$. Replacing $c$ by $c+4$ gives $(c+4,c+1,c+2,c+3)$, a cyclic shift by a $4$-cycle, hence an odd permutation, of the declared $(c+1,c+2,c+3,c+4)$: negative.
\end{itemize}
So the declared orientation is coherent. On $\{0,1,2,3\}=F_{02}$ the declared ordering is increasing, so it is the orientation $o$ of Section~\ref{ssec:cyclic}. Hence $o_{F_{ij}}$ is the sign of the permutation that sorts $(i,i+1,j,j+1)$, and $s_{F_{ij}}=o_{F_{ij}}\sgn\det(\text{sorted rows})=\sgn D_{ij}$, where $D_{ij}=\det(C_i,C_{i+1},C_j,C_{j+1})$; note $D_{ij}=D_{ji}$, because exchanging the two pairs of rows is an even permutation. This is \eqref{eq:facetsign}; it uses no property of the vectors except $D_{ij}\ne0$.

\emph{(b) Disjointness} (\add{n4-linking}, Lemma~A). A common point of $a_i$ and of the edge $-a_j=[-p_j,-p_{j+1}]$ of $-\Gamma$ gives $\alpha C_i+\beta C_{i+1}+\gamma C_j+\delta C_{j+1}=0$ with $\alpha,\beta,\gamma,\delta\ge0$, $(\alpha,\beta)\ne0$, $(\gamma,\delta)\ne0$. Adding the coefficients of equal vectors gives a relation with nonnegative coefficients, not all zero, among the distinct vectors of $e_i\cup e_j$; this set is $e_i$, three consecutive vertices, or $F_{ij}$, so by (F) its vectors are independent, a contradiction. In the same way two disjoint edges $a_i,a_j$ of $\Gamma$ do not meet (a common point gives a relation among the four vectors of $F_{ij}$), and two consecutive edges meet only in their common vertex (by (F) for three consecutive vertices); so $\Gamma$ is simple.

\emph{(c) A chain bounded by $\Gamma$.} Choose $u\in\R^4$ outside the span of every three of the vectors $C_0,\dots,C_{V-1}$ (finitely many subspaces of dimension at most $3$). Then $u$ is a regular value in the sense of \eqref{eq:n0}, since the boundary of a facet cone lies in the spans of triples of its vectors. By (F) and the choice of $u$, the vectors $-u,C_i,C_{i+1}$ are independent; let $\Delta_i$ be the geodesic triangle with the vertices $-u,C_i,C_{i+1}$ (positive multiples represent points of $\Sph$), oriented by this order, so that $\partial\Delta_i=[-u,C_i]+[C_i,C_{i+1}]-[-u,C_{i+1}]$. The terms $\pm[-u,C_i]$ cancel in the sum, so $\Sigma=\sum_i\Delta_i$ has $\partial\Sigma=\Gamma$.

\emph{(d) The meeting points of $\Sigma$ and $-\Gamma$.} Let $x$ be a common point of the closed triangle $\Delta_i$ and the closed arc $[-C_j,-C_{j+1}]$. Then, for a suitable representative,
\[
\alpha_0(-u)+\alpha_1C_i+\alpha_2C_{i+1}=-\beta_0C_j-\beta_1C_{j+1},\qquad\alpha_k,\beta_l\ge0,\ \alpha\ne0,\ \beta\ne0 .
\]
If $\alpha_0=0$ this is a common point of $a_i$ and $-a_j$, excluded by (b). So $\alpha_0>0$ and
\[
\alpha_0u=\alpha_1C_i+\alpha_2C_{i+1}+\beta_0C_j+\beta_1C_{j+1}.
\]
If $j\in\{i-1,i,i+1\}$, or if one of the four coefficients on the right vanishes, the right-hand side lies in the span of at most three of the $C_v$, which the choice of $u$ excludes. Hence $e_i$ and $e_j$ are disjoint, $F_{ij}$ is a facet, all five coefficients are positive, $u$ lies in the open cone $\intr\cone(C_i,C_{i+1},C_j,C_{j+1})$, and $x$ is an interior point of $\Delta_i$ and of the arc. Conversely, if $u=\lambda_1C_i+\lambda_2C_{i+1}+\lambda_3C_j+\lambda_4C_{j+1}$ with all $\lambda_k>0$ for a facet $F_{ij}$, then the vector $-u+\lambda_1C_i+\lambda_2C_{i+1}=-\lambda_3C_j-\lambda_4C_{j+1}$ represents a common point of $\Delta_i$ and $[-C_j,-C_{j+1}]$, and there is only one such point, because four of the five vectors $u,C_i,C_{i+1},C_j,C_{j+1}$ are independent, so a linear relation among them is unique up to a factor. The same holds with $i$ and $j$ exchanged. So $-\Gamma$ meets $\Sigma$ only in interior points of the triangles, and each facet whose open cone contains $u$ gives exactly two meeting points, one of $\Delta_i$ with $[-C_j,-C_{j+1}]$ and one of $\Delta_j$ with $[-C_i,-C_{i+1}]$; there are no others.

\emph{(e) Transversality and sign} (\add{n4-linking}, Lemma~C). At the point $x$ of (d), the ends of the arc $[-C_j,-C_{j+1}]$ do not lie on the great sphere $\spn(u,C_i,C_{i+1})$ of $\Delta_i$: by (F), $C_i,C_{i+1},C_j$ span a hyperplane, which does not contain $u$, so $\det(-u,C_i,C_{i+1},C_j)\ne0$, and likewise for $C_{j+1}$. So the arc crosses the sphere at $x$. Write $w_0=-u$, $w_1=C_i$, $w_2=C_{i+1}$, $y_0=-C_j$, $y_1=-C_{j+1}$ and $x=\alpha_0w_0+\alpha_1w_1+\alpha_2w_2$ with $\alpha_k>0$. A positive frame of $\Delta_i$ at $x$ is given by $w_1-w_0$, $w_2-w_0$, and the direction of the arc by $y_1-y_0$, each up to multiples of $x$, which do not change determinants of the form $\det(x,\cdot,\cdot,\cdot)$. The coordinates of $x,w_1-w_0,w_2-w_0$ in the basis $w_0,w_1,w_2$ form a matrix of determinant $\alpha_0+\alpha_1+\alpha_2>0$, so by the rule of Section~\ref{ssec:polygon} the intersection sign is $\sgn\det(x,w_1-w_0,w_2-w_0,y_1-y_0)=\sgn\det(w_0,w_1,w_2,y_1-y_0)$. Since $x$ is a positive combination of $y_0$ and $y_1$ and lies in $\spn(w_0,w_1,w_2)$, the numbers $\det(w_0,w_1,w_2,y_0)$ and $\det(w_0,w_1,w_2,y_1)$ have opposite signs, so the sign is $\sgn\det(w_0,w_1,w_2,y_1)$. (It does not change if the vectors are rescaled by positive factors, so the representatives do not matter.) Hence, substituting $u$ from (d) and moving $C_j$ over two places,
\begin{align*}
\sgn\det(-u,C_i,C_{i+1},-C_{j+1})&=\sgn\det(u,C_i,C_{i+1},C_{j+1})\\
&=\sgn\big(\tfrac{\beta_0}{\alpha_0}\det(C_j,C_i,C_{i+1},C_{j+1})\big)=\sgn D_{ij}.
\end{align*}
The other meeting point of the same facet has the sign $\sgn D_{ji}=\sgn D_{ij}$.

\emph{(f) The count.} By (d) and (e), $-\Gamma$ meets $\Sigma$ transversally in interior points of the triangles, so $\lk(\Gamma,-\Gamma)=I(-\Gamma,\Sigma)$ (Section~\ref{ssec:polygon}), and
\begin{align*}
\lk(\Gamma,-\Gamma)&=2\sum_{F_{ij}:\ u\in\intr\cone(C_i,C_{i+1},C_j,C_{j+1})}\sgn D_{ij}\\
&=2\sum_G s_G\,\big[u\in\intr\cone(C_g:g\in G)\big]=2n_0(u)=2\deg
\end{align*}
by (a) and \eqref{eq:n0}. Evenness follows. For the last statement, the maps of the definition of $\Dmax(V)$ have all minors nonzero and so satisfy the hypothesis, every $V$-gon in general position is the polygon $\Gamma$ of the map formed by its vertices, and a reflection of $\R^4$ changes the sign of $\deg$ and of $\lk$.
\end{proof}

The topological content is due to J.~Viro \cite[\S6, Theorem~2]{viroJ2007} (numbering of arXiv:\allowbreak math/0405364v1): for a null-homologous knot in $\R P^3$ the degree of a natural map defined from pairs of points of the knot is twice the self-linking coefficient, the linking number of the two lifts to $\Sph$ (the sign conventions of \cite{viroJ2007} have not been matched with ours). What is specific here is that $\partial C(V,4)$ is the secant complex of the $V$-gon, so that Bihan's degree on cyclic polytopes is that self-linking number. The case $n=2$ of this picture, where the degree is a winding number, is in \cite[Cor.~3.6]{bihan2026sparse}.

\subsection{The linking form}\label{ssec:linkingform}
Let $y_1,\dots,y_n\in\R^4$ be in general position (every four linearly independent) and $u$ generic. For directed edges $e=(a,b)$, $e'=(c,d)$ with four distinct ends put
\[
M_u(e,e')=\sgn\det(y_a,y_b,y_c,y_d)\cdot\big[u\in\intr\cone(y_a,y_b,y_c,y_d)\big],
\]
and $M_u(e,e')=0$ if $e,e'$ share an end. A closed directed polygon through the points is identified with the vector on directed edges that is $1$ on its edges.

\begin{proposition}[{\add{n4-two-polygon-bound}, \S1}]\label{prop:linkingform}
For any two closed polygons $c,c'$ through the points (shared vertices and edges, and $c=c'$, allowed), $c$ and $-c'$ are disjoint and $\lk(c,-c')=c^{\mathsf T}M_uc'$. In particular $\deg=\tfrac12\Gamma^{\mathsf T}M_u\Gamma$ for a vertex map on $C(V,4)$.
\end{proposition}

\begin{proof}
A common point of an arc of $c$ and of $-c'$ is a nontrivial nonnegative relation among at most four points. Cone $-c'$ from $u$: the cell $e\times e'$ contributes exactly when $u\in\intr\cone(e\cup e')$, with sign $\sgn\det$; pairs sharing a vertex span a $3$-space, which misses generic $u$.
\end{proof}

\subsection{The one-vertex count}
Take $u=-C_v$ in \eqref{eq:n0}. This is allowed: in the basis of a facet containing $v$ the vector $-C_v$ has coordinate $-1$ along $C_v$, so it lies in no closed cone of such a facet, and it lies on no hyperplane spanned by three other vectors because all minors are nonzero; so $-C_v$ is a regular value, and facets containing $v$ do not contribute. Hence, for every vertex $v$ \add{n4-same-sign},
\begin{equation}\label{eq:onevertex}
\deg=M_4(v):=\sum_{G\not\ni v,\ -C_v\in\intr\cone(C_G)} s_G .
\end{equation}
On $C(V,4)$ with $v=0$ the facets avoiding $0$ are the \emph{cells} $F_{ij}$, $1\le i$, $i+2\le j\le V-2$, of a staircase. Whether $-C_0\in\intr\cone(C_{F_{ij}})$, and the sign $s_{F_{ij}}$, are functions of the chirotope of $(-C_0,C_1,\dots,C_{V-1})$; this is the basis of the computations in Section~\ref{sec:exact}.

\begin{lemma}[fold lemma {\add{n4-same-sign}, Lemma~20.1}]\label{lem:fold}
On any oriented simplicial $3$-sphere with a vertex map, if $-C_v$ lies in the open cones of two facets $G,G'$ that share a triangle, then $s_G=-s_{G'}$.
\end{lemma}

\begin{proof}
Let $G=T\cup\{p\}$, $G'=T\cup\{q\}$ and let $\ell$ vanish on the three vectors of $T$. Since $G,G'$ induce opposite orientations on $T$, $s_G=s_{G'}$ exactly when $\ell(C_p),\ell(C_q)$ have opposite signs. Writing $-C_v$ as a positive combination over $G$ and over $G'$ gives $\ell(-C_v)=a_p\ell(C_p)=b_q\ell(C_q)$ with $a_p,b_q>0$, so $\ell(C_p),\ell(C_q)$ have the same sign.
\end{proof}

\subsection{Removing a vertex}
\begin{lemma}[{\add{n4-two-removal}, Lemma~A; the source states $V\ge7$, and the proof applies verbatim at $V=6$}]\label{lem:removal}
Let $V\ge6$, let $C$ be a vertex map on $C(V,4)$ and $C\setminus\{j\}$ the map on $C(V-1,4)$ obtained by deleting $C_j$ (the others in the same cyclic order). Then
\[
|\deg(C)-\deg(C\setminus\{j\})|\le \lambda_V,\qquad \lambda_V=\Big\lfloor\frac{V-3}{2}\Big\rfloor .
\]
\end{lemma}

\begin{proof}
Let $\Gamma'$ be the $(V-1)$-gon without $p_j$ and $\Delta_j$ the geodesic triangle $p_{j-1}p_jp_{j+1}$, so $\Gamma=\Gamma'+\partial\Delta_j$ as chains. All linking numbers below are defined (a meeting point would be a positive relation among at most four vectors). A triangle and its antipode lie in opposite open hemispheres, so $\lk(\partial\Delta_j,-\partial\Delta_j)=0$, and $\lk(X,-Y)=\lk(Y,-X)$ since the antipodal map preserves orientation. Hence $\lk(\Gamma,-\Gamma)=\lk(\Gamma',-\Gamma')+2I(-\Gamma',\Delta_j)$, i.e.\ $\deg(C)-\deg(C\setminus\{j\})=I(-\Gamma',\Delta_j)$. $\Delta_j$ lies in a great $2$-sphere $S$, and a geodesic arc shorter than $\pi$ not contained in $S$ meets $S$ at most once. Of the $V-1$ arcs of $-\Gamma'$, one lies in $S$ (the antipode of the side from $p_{j-1}$ to $p_{j+1}$) and its two neighbours end on $S$, so at most $V-4$ arcs cross $S$. They form a path, so their crossings of $S$ alternate in direction, and at most $\lceil(V-4)/2\rceil=\lambda_V$ have a given sign.
\end{proof}

The bound is attained for $V=7,\dots,20$ (checked in \add{n4-two-removal}).

\begin{corollary}[{\add{n4-two-removal}, \S2, Corollary; the step from even to odd $V$: \add{n4-max-degree-V17-V19}, \S4, remark~2}]\label{cor:removal}
$\Dmax(V)\le\Dmax(V-1)+\lfloor(V-3)/2\rfloor$. In particular $\Dmax(2m+1)\le\Dmax(2m)+m-1$, and $D(2m)+m-1=D(2m+1)$, so the cyclic conjecture at an odd $V$ follows from the conjecture at $V-1$.
\end{corollary}

%% file: sec4-lower.tex
\section{The lower bound and same-sign maps}\label{sec:lower}

\subsection{The extremal maps}
\begin{theorem}[{\cite[Theorem~5.2]{bear2026hexagon}} (odd $V$); \add{n4-same-sign}, Proposition~20.5 (even $V$)]\label{thm:lower}
For every $V\ge5$ there is a vertex map on $\partial C(V,4)$, all of whose facets are positively oriented, of degree $D(V)$. Hence $\Dmax(V)\ge D(V)$ and $\kappa\ge1/8$.
\end{theorem}

\begin{proof}[Sketch]
For odd $V=2m+1$ take $C_i=(-1)^i(\cos t_i,\sin t_i,\cos3t_i,\sin3t_i)$ with $t_i=\pi i/V$. Since $(-1)^i\cos kt=\cos(kt+\pi i)$ and, for odd $k$, $kt+\pi i\equiv k(t+\pi i)\pmod{2\pi}$, one angle shift works for $k=1$ and $k=3$ at once, and $C_i$ is the point of the symmetric moment curve $(\cos s,\sin s,\cos3s,\sin3s)$ of Barvinok and Novik \cite{barvinoknovik2008} at $s_i=2\pi i(m+1)/V$, and
\[
\det(C_a,C_b,C_c,C_d)=16\prod_{p<q}\sin(s_q-s_p)
\]
over the four angles, which never vanishes for distinct $V$-th roots of unity with $V$ odd. \emph{(Observed here, not in the addenda.)} Since $2(m+1)=V+1$, $\sin(s_q-s_p)=(-1)^{q-p}\sin((q-p)\pi/V)$ with $\sin((q-p)\pi/V)>0$, so for $a<b<c<d$
\begin{equation}\label{eq:thmCsign}
\sgn\det(C_a,C_b,C_c,C_d)=(-1)^{(b-a)+(c-a)+(d-a)+(c-b)+(d-b)+(d-c)}=(-1)^{a+b+c+d}.
\end{equation}
Paper~1 shows that all facets have one sign \cite[Theorem~5.2]{bear2026hexagon}; by \eqref{eq:thmCsign} and \eqref{eq:facetsign} that sign is $+$ (for instance $s_{F_{0,2}}=\sgn\det(C_0,C_1,C_2,C_3)=(-1)^6=+1$). Paper~1 also shows $|\deg|=m(m-1)/2=D(V)$, by a direct count. By \eqref{eq:thmCsign} the map has the chirotope $(-1)^{a+b+c+d}$ of the alternating map of Remark~\ref{rem:moment}, so the count of that remark gives $\deg=D(V)$ again, independently of Paper~1 (the identification of the two chirotopes is observed here). (This agrees with the observation that $\Gamma$ is a polygon on a $(p,q)$ torus curve with $(p,q)=((V-1)/2,(V-3)/2)$, whose smooth self-linking is $pq$; cf.\ \add{n4-linking}, \S7.)

For even $V$, insert a vertex $C_N=\frac12(C_j+C_{j+1})+\delta g$ into the odd map with $V-1$ vertices. For small $\delta>0$: the facets not involving $N$ keep their determinants; the facets $(j,N),(k,k+1)$ and $(N,j+1),(k,k+1)$ have determinant $\frac12\det(C_j,C_{j+1},C_k,C_{k+1})+O(\delta)$; and the two remaining facets $(j-1,j),(N,j+1)$ and $(j,N),(j+1,j+2)$ have determinants $\delta f_1(g)$, $\delta f_2(g)$ with linearly independent linear forms $f_1,f_2$ (their kernels are the spans of $C_{j-1},C_j,C_{j+1}$ and of $C_j,C_{j+1},C_{j+2}$, which differ because $\{j-1,j,j+1,j+2\}$ is a facet), so a nonempty open cone of directions $g$ keeps every facet positive. The degree does not change: for a fixed generic $y$, at $\delta=0$ the cones of the two new facets of the second kind subdivide the old cone of $(j,j+1),(k,k+1)$ and the cones of the last two facets are $3$-dimensional, so for small $\delta$ no membership changes \add{n4-same-sign}, \S4.
\end{proof}

\begin{remark}[the alternating moment-curve map]\label{rem:moment}
Let $C_k=(-1)^k(1,k,k^2,k^3)$, $k=0,\dots,V-1$. The vectors $y_k=(-1)^kC_k$ lie on the moment curve, so every $4\times4$ minor of the $y_k$ is positive, and for $a<b<c<d$
\[
\sgn\det(C_a,C_b,C_c,C_d)=(-1)^{a+b+c+d}.
\]
By \eqref{eq:facetsign}, a facet $F_{ij}$ with $i+1<j\le V-2$ has sign $(-1)^{2i+2j+2}=+1$, while the $V-3$ facets $\{V-1,0,j,j+1\}$, $1\le j\le V-3$, through the edge $\{V-1,0\}$ have sign $\sgn\det(C_{V-1},C_0,C_j,C_{j+1})=-(-1)^{V-1+2j+1}=(-1)^{V+1}$. So at odd $V$ the map is same-sign; at even $V$ the $V-3$ facets through $\{V-1,0\}$ are negative (the batch-46 review report in the folder \add{n4-max-degree-V17-V19}, \S C3).

\emph{At every $V$, $\deg=D(V)$} (the same review report, \S C5). Take $v=0$ in \eqref{eq:onevertex}. For a cell $F_{ij}$ ($1\le i$, $i+2\le j\le V-2$) the facet sign is $+1$, as just shown. Substituting $-C_0$ for $C_i$, $C_{i+1}$, $C_j$, $C_{j+1}$ in turn gives the four Cramer determinants
\begin{gather*}
-\det(C_0,C_{i+1},C_j,C_{j+1}),\qquad \det(C_0,C_i,C_j,C_{j+1}),\\
-\det(C_0,C_i,C_{i+1},C_{j+1}),\qquad \det(C_0,C_i,C_{i+1},C_j),
\end{gather*}
with signs $-(-1)^i$, $-(-1)^i$, $-(-1)^j$, $-(-1)^j$. So $-C_0\in\intr\cone(C_{F_{ij}})$ exactly when $i$ and $j$ are both odd. The odd numbers in $[1,V-2]$ number $m=\lfloor(V-1)/2\rfloor$, any two of them differ by at least $2$, and every counted cell is positive, so $\deg=M_4(0)=\binom m2=D(V)$, for both parities of $V$. The argument uses only the signs of the minors, so it applies to every configuration with $\det(y_a,y_b,y_c,y_d)>0$ for all $a<b<c<d$. Exact computation agrees (\add{n4-max-degree-V17-V19}, \S1, for $5\le V\le23$, checked by three separate methods for $V\le22$ in the review). The same alternating coefficient pattern (Vandermonde columns with alternating signs) gives Bihan's systems with $\binom{N-1}{n}$ positive solutions \cite[\S5.4 and Corollary~5.8]{bihan2026positive}.
\end{remark}

\begin{remark}[rigidity, computational]\label{rem:rigid}
For $V=5,7,9,11,13$ exactly one uniform chirotope on $0,\dots,V-1$ satisfies all three-term relations and has one-vertex count at least $D(V)$ at every vertex: the alternating one, $\chi(abcd)=(-1)^{a+b+c+d}$ (exhaustive SAT enumeration, uniqueness by a DRAT-checked unsatisfiability after excluding it; \add{n4-max-degree-V17-V19}, \S4, remark~3, where it is marked ``checked, not used''; the referee scripts for it are not runnable as shipped). For real maps this says that at these $V$ the degree is $D(V)$ if and only if the vectors $y_k=(-1)^kC_k$ have all $4\times4$ (maximal) minors positive: ``only if'' is the enumeration, and ``if'', which holds at every $V$, is the direct count of Remark~\ref{rem:moment}. At even $V$ there are many extremal chirotopes ($216$ at $V=6$). This observation is not used below.
\end{remark}

\subsection{Same-sign maps}
For a sign assignment $\chi$ on the $4$-subsets of $\{0,\dots,V-1\}$ (not necessarily coming from vectors), define facet signs by \eqref{eq:facetsign} with $\chi$ in place of $\sgn\det$, call $v$ a \emph{sink} of a facet $G\not\ni v$ if $-C_v\in\intr\cone(C_G)$ in the sense of Cramer's rule (Section~\ref{ssec:chirotopes}, with the label of $C_v$ negated), and let $M_4(v)$ be the signed number of facets of which $v$ is a sink, as in \eqref{eq:onevertex}.

\begin{theorem}[{\add{n4-same-sign}, Theorems~20.3 and 20.4}]\label{thm:samesign}
For every $V\ge5$, the largest degree of a vertex map on $\partial C(V,4)$ with every facet positively oriented is exactly $D(V)$. More generally, if a sign assignment $\chi$ satisfies the three-term Grassmann--Pl\"ucker relations and all facets avoiding a vertex $v$ are positive, then $M_4(v)\le D(V)$.
\end{theorem}

The proof has three steps. Fix $v=0$; the cells $F_{ij}$, $1\le i$, $i+2\le j\le V-2$, form a staircase $D_0$ with rows of lengths $V-4,V-5,\dots,1$.

\begin{lemma}[edge lemma {\add{n4-same-sign}, Lemma~20.2}]\label{lem:edge}
Let $x,y$ be vertices at cyclic distance at least $3$, so that the four facets around the edge $xy$ are $\{x-1,x,y-1,y\}$, $\{x-1,x,y,y+1\}$, $\{x,x+1,y-1,y\}$, $\{x,x+1,y,y+1\}$. If these four facets are positive, then a vertex $v$ outside them is a sink of at most one of them.
\end{lemma}

\begin{proof}
Project $\R^4\to\R^4/\spn(C_x,C_y)\cong\R^2$, $C_p\mapsto w_p$. The vertex $v$ is a sink of $\{x,y,p,q\}$ only if $-w_v$ lies in the open sector spanned by $w_p,w_q$. Up to one common sign the four facet signs are the signs $\det(w_p,w_q)$ of the four steps of the closed link polygon $(x-1,y-1,x+1,y+1)$. If all four are positive, the polygon turns the same way at each step by an angle in $(0,\pi)$; the total turning lies in $(0,4\pi)$ and is a multiple of $2\pi$, so it is $2\pi$, and the four open sectors are pairwise disjoint. Besides the facet minors only $-C_v\notin\spn(C_x,C_y)$ is used. For a sign assignment the argument only uses that $\chi(x,y,\cdot,\cdot)$ is a rank-$2$ chirotope, which the three-term relations through $\{x,y\}$ guarantee, and every rank-$2$ chirotope is realisable in $\R^2$.
\end{proof}

Horizontally or vertically adjacent cells of $D_0$ share a triangle, so by the fold lemma (Lemma~\ref{lem:fold}, which uses no relation between the signs) they are not both counted with sign $+$; diagonally adjacent cells are opposite facets around an edge whose other two facets are also cells (at the boundary of the staircase the diagonal pairs share a triangle and the fold lemma applies). So for a same-sign map the sinks of $0$ form an independent set in the king's graph on $D_0$.

\begin{lemma}[{\add{n4-same-sign}, Lemma~20.3a}]\label{lem:king}
The king's graph on $D_0$ has independence number $D(V)=T(\lambda_V)$, where $T(\lambda)=\lambda(\lambda+1)/2$ and $\lambda_V=\lfloor(V-3)/2\rfloor$.
\end{lemma}

\begin{proof}
Group the rows in pairs $(1,2),(3,4),\dots$ (at odd $V$ the last row, of length $1$, stands alone). Two paired rows have lengths $L$ and $L-1$ and end in the same column, and grouping their columns in pairs from the right covers them by $\lceil L/2\rceil$ cliques. Summing over $L=V-4,V-6,\dots$ gives $T(\lambda_V)$. Every other cell of every other row, from the right, is an independent set of that size.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:samesign}]
By \eqref{eq:onevertex}, $\deg=M_4(0)$ is the number of sinks of $0$ for a same-sign map, which is at most $T(\lambda_V)=D(V)$ by the two lemmas; the same argument applies to $M_4(v)$ for a sign assignment as stated. The lower bound is Theorem~\ref{thm:lower}.
\end{proof}

For maps with facets of both signs the edge lemma fails: with a negative facet around an edge, two opposite sinks occur, already for real $7$-point configurations \add{n4-same-sign}, \S5.

%% file: sec5-exact.tex
\section{Exact values for small \texorpdfstring{$V$}{V}}\label{sec:exact}

\begin{theorem}[\add{n4-max-degree-V17-V19}, Thm.~39.1, \S1; \add{n4-max-degree-V16-V21}, Thm.~40.1]\label{thm:exact}
For $5\le V\le17$ and for $V\in\{19,21\}$, $\Dmax(V)=D(V)$:
\begin{center}
\begin{tabular}{c|ccccccccccccccc}
$V$ & 5&6&7&8&9&10&11&12&13&14&15&16&17&19&21\\\hline
$\Dmax(V)$ & 1&1&3&3&6&6&10&10&15&15&21&21&28&36&45
\end{tabular}
\end{center}
\end{theorem}

The lower bounds are Theorem~\ref{thm:lower}. Earlier proofs of some of these values are in Paper~1 ($V=9$, as $\mathcal D(4,4)=\{0,\dots,6\}$, \cite[Theorem~7.1]{bear2026hexagon}), \add{n4-neighbourly} ($V=9,11,13$) and \add{n4-sparse-and-V14} ($V=14,15$); the method below re-proves every value with $V\le15$.

\subsection{One formula per \texorpdfstring{$V$}{V}}
Put $w=-C_0$. By \eqref{eq:onevertex}, $\deg=\sum s_{F_{ij}}[w\in\intr\cone(C_{F_{ij}})]$ over the cells $F_{ij}$ avoiding $0$, and every term is a function of the chirotope $\chi$ of $(w,C_1,\dots,C_{V-1})$ (Section~\ref{ssec:chirotopes}). Replacing $C_0$ by $-C_0$ changes the sign of every minor containing that label and preserves the three-term relations.

\begin{definition}[the formula $G(V)$]
Boolean variables: the $\binom V4$ signs $\chi(T)$, one for each $4$-element set $T$ of labels. Clauses: (a) the three-term Grassmann--Pl\"ucker relations whose six labels include $w$; (b) for each cell an indicator $P$, true only if the cell is positive and contains $w$, and an indicator $N$, forced true if the cell is negative and contains $w$; (c) the cardinality constraint $\sum P-\sum N\ge D(V)+1$ (sequential counter).
\end{definition}

Every real map with $\deg\ge D(V)+1$ gives a model of $G(V)$, and the mirror map handles $\deg\le-D(V)-1$. Hence:

\begin{proposition}[soundness; \add{n4-max-degree-V17-V19}, \S2]\label{prop:soundness}
If $G(V)$ is unsatisfiable then $\Dmax(V)\le D(V)$.
\end{proposition}

The fold lemma needs no relation between signs, and the membership clauses already imply it; no relation away from the vertex $w$ and no other fact of real geometry is used. The encoder was validated both ways \add{n4-max-degree-V17-V19}, \S2: on $152$ exact real maps ($V=5,\dots,12$) the real chirotope satisfies every clause, and with $\chi$ fixed to it the formula is satisfiable at the exact count $J$ and at $J-1$ and unsatisfiable at $J+1$; at threshold $D(V)$ it is satisfiable for $V=5,\dots,13$; without the Grassmann--Pl\"ucker relations it is satisfiable for $V=8,\dots,12$, so the relations are essential.

\subsection{The certificates}
$G(V)$ was solved by CaDiCaL \cite{cadical2024} (release 2.1.3; at $V=16,21$ the version is not recorded in the logs) with a DRAT proof, checked by \texttt{drat-trim} \cite{drattrim2014}; Table~\ref{tab:certs} lists the sizes and times.
\begin{table}[ht]
\caption{The DRAT certificates for the upper bounds of Theorem~\ref{thm:exact}.}\label{tab:certs}
\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rrrrrl}
\toprule
$V$ & $D(V)$ & variables / clauses & solve & proof & check \\
\midrule
$5$--$13$ & $1$--$15$ & $\le 2{,}574$ / $\le193{,}920$ & $\le 2.4$\,s & $\le 2.2$\,MB & verified \\
$14$ & $15$ & $3{,}880$ / $314{,}780$ & $77$\,s & $35.7$\,MB & verified \\
$15$ & $21$ & $5{,}369$ / $488{,}664$ & $6.6$\,s & $4.6$\,MB & verified \\
$17$ & $28$ & $10{,}002$ / $1{,}063{,}804$ & $88$\,s & $27.9$\,MB & verified \\
$19$ & $36$ & $17{,}147$ / $2{,}083{,}176$ & $900$\,s & $185$\,MB & verified \\
\midrule
$16$ & $21$ & $7{,}576$ / $732{,}432$ & 16 cubes, $453$--$757$\,s each & $139$--$202$\,MB each & verified, not kept\\
$21$ & $45$ & $27{,}584$ / $3{,}764{,}556$ & 16 cubes, $4{,}997$--$17{,}296$\,s each & $670$--$889$\,MB each & verified, not kept\\
\bottomrule
\end{tabular}
\end{table}

For $V=16$ and $V=21$ the formula was split into $16$ cubes by fixing the signs of four minors through $w$; since every sign vector occurs, the cubes are unsatisfiable together exactly when $G(V)$ is.

\emph{Standard of evidence.} As everywhere in this paper (Section~\ref{ssec:checked}), the referees here are AI reviewers, never humans. For $V\le15$, $17$, $19$ the referee of \add{n4-max-degree-V17-V19} produced and checked the DRAT proofs itself, with a separately written encoder. For $V=16$ and $V=21$ the proofs ($2.6$\,GB and $12.5$\,GB) were checked by \texttt{drat-trim} on the project's machines and then deleted; the formulas and all $32$ cubes rebuild byte for byte from the public encoder with python-sat 1.9.dev27 (SHA-256 sums in the addendum). At $V=16$ referees re-solved and re-checked three of the cubes (two with CaDiCaL 2.1.3, reproducing the logged proof sizes exactly, one with CaDiCaL 3.1.1); at $V=21$ the referee rebuilt and audited every cube and log line but re-solved none (re-solving all $16$ would take about $45$ core-hours).

\subsection{Consequences}
\begin{corollary}[derived here]\label{cor:open18}
$\Dmax(18)\le 35$, $\Dmax(20)\le 44$, $\Dmax(22)\le 54$ and $\Dmax(23)\le 64$.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:removal} with $\Dmax(17)=28$, $\Dmax(19)=36$, $\Dmax(21)=45$ and $\lfloor(V-3)/2\rfloor=7,8,9$; then once more, $\Dmax(23)\le54+10$.
\end{proof}

\begin{remark}
The content is at even $V$: by Corollary~\ref{cor:removal} the bound $D(2m)$ implies the bound $D(2m+1)$, and in the solver runs the even formulas are much harder ($G(16)$ gave no answer in $1150$\,s unsplit, \add{n4-max-degree-V17-V19}, \S4, remark~2; this timing is from the original solver run recorded in that addendum and was not reviewed).
\end{remark}

%% file: sec6-sphere.tex
\section{The main theorem, and conventions on the 3-sphere}\label{sec:sphere}

Sections~\ref{sec:sphere}--\ref{sec:proofs} prove the following theorem and its corollaries. Their hypotheses are stated in full; neither the general-position convention of Section~\ref{ssec:polygon} nor the convention of Section~\ref{ssec:cyclic} that all $4\times4$ minors of a vertex map are nonzero is assumed in these sections. In particular, in Corollary~\ref{cor:main}(b) a vertex map has the meaning of Section~\ref{ssec:vertexmaps} (the vectors of every facet linearly independent).

\begin{theorem}\label{thm:main}
Let $P$ and $Q$ be closed geodesic polygons on $\Sph$ with $L$ and $L'$ vertices respectively ($L,L'\ge3$, consecutive vertices not antipodal), and suppose that $P$ and $-Q$ are disjoint. Then
\[
|\lk(P,-Q)|\ \le\ \frac{LL'}4 .
\]
\end{theorem}

\begin{corollary}\label{cor:main}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a closed geodesic polygon $G$ with $V\ge3$ vertices is disjoint from $-G$, then $|\lk(G,-G)|\le V^2/4$.
\item Let $V\ge5$, and let $C_0,\dots,C_{V-1}\in\R^4$ be a vertex map on the boundary of the cyclic polytope $C(V,4)$ whose facet minors are all nonzero. Then its degree satisfies
\[
|\deg|\ \le\ \Big\lfloor\frac{V^2}8\Big\rfloor .
\]
\end{enumerate}
\end{corollary}

\begin{corollary}\label{cor:R3}
Two disjoint closed polygons in $\R^3$ with $m\ge3$ and $n\ge3$ edges satisfy $|\lk|\le mn/4$.
\end{corollary}

Theorem~\ref{thm:main} and Corollaries~\ref{cor:main}(a) and \ref{cor:R3} are proved in full from standard facts. Corollary~\ref{cor:main}(b) uses in addition the identity $\deg=\frac12\lk(G,-G)$ (Theorem~\ref{thm:linking}), proved in Section~\ref{sec:linking} for vertex maps with nonzero facet minors and used in Section~\ref{sec:proofs}, and the degree formula \eqref{eq:n0}. The proof of Theorem~\ref{thm:main} has four parts: the conventions and Lemma~\ref{lem:zero} below; a bound for the linking number of a polygon with another polygon and its antipode by crossings with great spheres through the edges (Theorem~\ref{thm:Z}, Section~\ref{sec:theoremZ}); an exact identity (Lemma~\ref{lem:identity}, Section~\ref{sec:identity}); and a finite inequality for two triples of vectors (Proposition~\ref{prop:twotriple}, Section~\ref{sec:twotriple}). Section~\ref{sec:proofs} puts them together.

\subsection{Conventions}\label{ssec:conventions}

\emph{Vectors.} We write $\det(a,b,c,d)$ for the determinant of the matrix with rows $a,b,c,d$, and $\chi(a,b,c,d)$ for its sign. Points of $\Sph$ may be represented by any positive multiples. If $p$ and $q$ are not antipodal, $[p,q]$ denotes the short geodesic arc from $p$ to $q$. We write $\iota(x)=-x$ for the antipodal map. A \emph{great sphere} is the intersection of $\Sph$ with a $3$-dimensional subspace, and we use the same letter for both.

In Sections~\ref{sec:sphere}--\ref{sec:proofs} chains are added and subtracted as chains: $-X$ is the chain $X$ with the opposite orientation, and the antipodal image of a chain $X$ is written $\iota X$. A minus sign in front of a point is the antipodal point, and for a closed polygon $Q$ given by its vertices, $-Q$ is the polygon through the antipodal vertices; as a chain it is $\iota Q$. (This refines the convention of Section~\ref{ssec:polygon}, which is used only for polygons there.)

\emph{Orientation.} $\Sph$ is oriented by the rule that a basis $(t_1,t_2,t_3)$ of the tangent space at $z$ is positive iff $\det(z,t_1,t_2,t_3)>0$ (as in Section~\ref{ssec:polygon}). Since $\iota$ has determinant $+1$ on $\R^4$, it preserves this orientation.

\emph{Triangles.} For independent $a,b,c$ let $T(a,b,c)$ be the geodesic triangle with these vertices, oriented by their order. Thus $\partial T(a,b,c)=[a,b]+[b,c]-[a,c]$. The push-forward of $T(a,b,c)$ under $\iota$ is $\iota T(a,b,c)=T(-a,-b,-c)$, and $\partial(\iota T)=\iota(\partial T)$.

\emph{Crossings.} Let $K=\spn(a,b,c)$, and let $[p,q]$ be an arc with $p,q\notin K$ and $\chi(a,b,c,p)\ne\chi(a,b,c,q)$. Then $[p,q]$ meets $K$ in exactly one point, which is of the form $y=sp+tq$ with $s,t>0$. We call $e:=\chi(a,b,c,q)$ the \emph{direction} of the crossing. If $Q$ is a closed polygon that has no vertex on $K$ and does not meet the edges of $T(a,b,c)$, we let $I(Q,T(a,b,c))$ be the sum of $e$ over the edges of $Q$ that cross $K$ in an interior point of $T(a,b,c)$. This is the usual intersection number: if $z=\alpha a+\beta b+\gamma c$ with $\alpha,\beta,\gamma>0$, then
\[
\det(z,\,b-a,\,c-a,\,q)=(\alpha+\beta+\gamma)\det(a,b,c,q),
\]
so the orientation of $T$ followed by the direction of the arc is positive iff $e=+1$. We extend $I$ linearly to chains of triangles.

\emph{Linking number.} For disjoint $1$-cycles $Q$ and $B$ we put $\lk(Q,B):=I(Q,\Sigma)$, where $\Sigma$ is a $2$-chain of triangles with boundary $B$ such that $Q$ has no vertex on the great spheres of the triangles and does not meet their edges. Such a chain exists when no vertex of $Q$ lies on a great circle through an edge of $B$: for $B=\sum_k[b_k,b_{k+1}]$ and a generic point $o\in\Sph$ (off finitely many great spheres and the $2$-dimensional sets of points $o$ for which an arc $[o,b_k]$ meets $Q$), the cone $\sum_kT(o,b_k,b_{k+1})$ is such a chain. This position is reached by an arbitrarily small motion of the vertices of $Q$ that keeps $Q$ and $B$ disjoint, and $\lk(Q,B)$ is thereby defined for all disjoint $Q$ and $B$ (the value does not depend on the motion, by the invariance under homotopy below). We use the following standard facts. The number $\lk(Q,B)$ does not depend on $\Sigma$, because $H_2(\Sph)=0$. It is bilinear and symmetric, and it is invariant under homotopies during which the two cycles stay disjoint. Moreover $\lk(\iota Q,\iota B)=\lk(Q,B)$, and a reflection of $\R^4$ changes the sign of $\lk$. (Section~\ref{ssec:polygon} defines $\lk(A,B)$ with a chain bounded by the first curve; by the symmetry of $\lk$ the two definitions agree.)

\emph{Sign of a crossing about an arc.} A crossing of an edge $[p,q]$ with a great sphere that contains the arc $[g,h]$ is called \emph{positive about $[g,h]$} if $\det(p,q,g,h)>0$, and \emph{negative about $[g,h]$} if $\det(p,q,g,h)<0$. This sign depends neither on an orientation of the sphere nor on the choice of the sphere through $[g,h]$. Note that $\det(p,q,g,h)=\det(g,h,p,q)$.

\begin{lemma}\label{lem:zero}
Let $[p,q]$ cross $K=\spn(a,b,c)$ in $y=\alpha a+\beta b+\gamma c$ with direction $e$. Then
\[
\sgn\alpha=e\,\chi(b,c,p,q),\qquad \sgn\beta=-e\,\chi(a,c,p,q),\qquad \sgn\gamma=e\,\chi(a,b,p,q).
\]
\end{lemma}

\begin{proof}
Write $y=sp+tq$ with $s,t>0$. Replacing one of the vectors $a,b,c$ by $y$ in $\det(a,b,c,q)$, we obtain
\begin{itemize}[leftmargin=1.5em]
\item $\alpha\det(a,b,c,q)=\det(y,b,c,q)=s\det(p,b,c,q)=s\det(p,q,b,c)$, because $q$ is moved over two places;
\item $\beta\det(a,b,c,q)=\det(a,y,c,q)=s\det(a,p,c,q)=-s\det(p,a,c,q)=-s\det(p,q,a,c)$;
\item $\gamma\det(a,b,c,q)=\det(a,b,y,q)=s\det(a,b,p,q)$.
\end{itemize}
Dividing by $\det(a,b,c,q)$, whose sign is $e$, and using $s>0$ gives the three formulas, since $\det(p,q,g,h)=\det(g,h,p,q)$ for all $g,h$.
\end{proof}

The lemma has two consequences.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cons:i} If $\gamma\ne0$, then $e\sgn\gamma=+1$ iff the crossing is positive about $[a,b]$.
\item\label{cons:ii} If $\beta\ne0$, then $e\sgn\beta=-1$ iff the crossing is positive about $[a,c]$.
\end{enumerate}

For a crossing point $y=\alpha a+\beta b+\gamma c$ with nonzero coordinates, put $\tau(y)=+1$ if all three coordinates are positive, $\tau(y)=-1$ if all three are negative, and $\tau(y)=0$ otherwise. Since $\chi(-a,-b,-c,q)=-\chi(a,b,c,q)$, we have
\begin{equation}\label{eq:tau}
I\big(Q,\,T(a,b,c)+\iota T(a,b,c)\big)=\sum e\,\tau(y)\quad\text{over all crossings $y$ of $Q$ with $K$.}
\end{equation}

%% file: sec7-theoremZ.tex
\section{The linking number of a polygon with another polygon and its antipode}\label{sec:theoremZ}

\begin{theorem}\label{thm:Z}
Let $B=(y_0,\dots,y_{n-1})$, $n\ge3$, be a closed polygon any $\min(4,n)$ of whose vertices are independent. For each $i$ mod $n$ let $M_i$ be a great sphere containing $[y_i,y_{i+1}]$. Let $Q$ be a closed polygon that is disjoint from $B$ and $\iota B$, that has no vertex on any $M_i$, and for which $\det(p,q,y_i,y_{i+1})\ne0$ whenever the edge $[p,q]$ of $Q$ crosses $M_i$. Let $N_i^+$ and $N_i^-$ be the numbers of crossings of $Q$ with $M_i$ that are positive and negative about $[y_i,y_{i+1}]$. Then
\[
\lk(Q,\,B+\iota B)\ \le\ \sum_i\Big(N_i^++\tfrac12N_i^-\Big).
\]
\end{theorem}

\begin{proof}
\textbf{(a) Tilting.} Put $\Pi_i=\spn(y_i,y_{i+1})$, and rotate each $M_i$ by a small angle about $\Pi_i$. If the angles are small enough, no vertex of $Q$ lies on a rotated sphere and the same edges of $Q$ cross $M_i$ as before. The sign of such a crossing about $[y_i,y_{i+1}]$ depends only on the edge of $Q$. Hence the numbers $N_i^+$ and $N_i^-$ do not change. We claim that arbitrarily small angles can be chosen such that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{tilt:1} $y_i$ lies on $M_a$ only for $a=i-1$ and $a=i$;
\item\label{tilt:2} for every set of at most four of the spheres $M_a$, their normals are independent.
\end{enumerate}
For \ref{tilt:1}, let $a\ne i-1,i$. The vectors $y_i,y_a,y_{a+1}$ are distinct vertices of $B$ and hence independent. So $y_i\notin\Pi_a$, and exactly one great sphere through $\Pi_a$ contains $y_i$. This excludes finitely many positions of each $M_a$.

For \ref{tilt:2}, note that the normal $n_a$ of $M_a$ ranges over the $2$-dimensional space $W_a$, the orthogonal complement of $\Pi_a$. By Rado's theorem on independent transversals \cite{rado1942} (applied to bases of the spaces $W_a$), independent vectors $n_a\in W_a$ can be chosen for a finite set of indices iff any $r$ of these spaces together span a space of dimension at least $r$, for every $r$. This condition holds here for sets of at most four indices. Indeed, $\dim W_a=2$. Two different edges of $B$ span different planes, so two different spaces $W_a$ span at least three dimensions; this settles $r=2$ and $r=3$. Among four different edges of an $n$-gon ($n\ge4$) there are two disjoint ones $a,b$; for these $\Pi_a$ and $\Pi_b$ intersect in $0$, so $W_a$ and $W_b$ span $\R^4$. This settles $r=4$. The dependence of three or four normals is a system of polynomial equations in the normals. It therefore holds only on a proper algebraic subset of the product of the spaces $W_a$, whose complement is dense. This proves the claim.

From now on we assume \ref{tilt:1} and \ref{tilt:2}. (In the application in Section~\ref{sec:proofs} the original spheres can violate \ref{tilt:1}, so this step cannot be omitted.)

\textbf{(b) A triangulation.} Take a convex $n$-gon with corners $0,\dots,n-1$ in cyclic order. Corner $i$ corresponds to the sphere $M_i$, and the side $(i,i+1)$ corresponds to the vertex $y_{i+1}$, which lies on $M_i$ and $M_{i+1}$. Let $s_1,\dots,s_n$ be the sequence $0,n-1,1,n-2,2,\dots$ of all corners, and consider the triangles $\{s_m,s_{m+1},s_{m+2}\}$, $1\le m\le n-2$. The first triangle cuts off the corner $s_1$, whose neighbours are $s_2$ and $s_3$. In the remaining polygon the corner $s_2$ has the neighbours $s_3$ and $s_4$, and so on. Hence these triangles form a triangulation of the $n$-gon. A term of a sequence belongs to at most three triples of consecutive terms, so every corner $i$ belongs to $k_i$ triangles with $1\le k_i\le3$.

\textbf{(c) Nodes and faces.} For each triangle $t=\{a,b,c\}$ of the triangulation, the spheres $M_a,M_b,M_c$ have exactly two common points on $\Sph$, by \ref{tilt:2}, and these are antipodal. Let the \emph{node} $q_t$ be one of them. Fix a corner $i$, put $k=k_i$, let $t_1,\dots,t_k$ be the triangles at the corner $i$ in the order from the side $(i,i+1)$ to the side $(i-1,i)$, and write $q_s$ for the node of $t_s$. The points in question lie as follows.
\begin{itemize}[leftmargin=1.5em]
\item The points $y_{i+1}$ and $q_1$ lie on $M_i$ and $M_{i+1}$, because $t_1$ contains the side $(i,i+1)$.
\item The points $q_k$ and $y_i$ lie on $M_{i-1}$ and $M_i$, because $t_k$ contains the side $(i-1,i)$.
\item Consecutive triangles $t_s$ and $t_{s+1}$ share a diagonal $(i,a)$, so $q_s$ and $q_{s+1}$ lie on $M_i$ and $M_a$.
\end{itemize}
In particular all these points lie on $M_i$. Put
\[
E_i=T(y_i,y_{i+1},q_1)+\sum_{1\le s<k}T(y_i,q_s,q_{s+1}).
\]
These triangles and their edges are well defined, for the following reasons.
\begin{itemize}[leftmargin=1.5em]
\item \emph{The points $y_i,y_{i+1},q_1$ are independent.} By \ref{tilt:1}, $y_i$ is not on $M_{i+1}$. So the intersection of $\Pi_i$ with $M_{i+1}$ is the line through $y_{i+1}$. If $q_1$ were in $\Pi_i$, then $q_1=\pm y_{i+1}$, and $y_{i+1}$ would lie on the third sphere of $t_1$, contrary to \ref{tilt:1}.
\item \emph{We have $q_k\ne\pm y_i$,} because by \ref{tilt:1} $y_i$ does not lie on the third sphere of $t_k$.
\item \emph{We have $q_s\ne\pm q_{s+1}$.} Otherwise the four different spheres that belong to $t_s$ and $t_{s+1}$ would have a common point, contrary to \ref{tilt:2}.
\item \emph{The points $y_i,q_s,q_{s+1}$ are independent.} By the previous item, $q_s$ and $q_{s+1}$ span the intersection of $M_i$ and $M_a$, where $(i,a)$ is the common diagonal. Since $a\ne i-1,i$, the point $y_i$ is not on $M_a$, by \ref{tilt:1}.
\end{itemize}
The arcs $[y_i,q_s]$ cancel in the boundary, and we obtain
\[
\partial E_i=[y_i,y_{i+1}]+[y_{i+1},q_1]+[q_1,q_2]+\dots+[q_{k-1},q_k]+[q_k,y_i].
\]

\textbf{(d) The faces close up.} A diagonal $(a,b)$ divides the $n$-gon into a part $X$, which contains the sides $(a,a+1)$ and $(b-1,b)$, and a part $X'$, which contains the sides $(b,b+1)$ and $(a-1,a)$. In the chosen order, the triangles at the corner $a$ pass from $X$ to $X'$, and the triangles at the corner $b$ pass from $X'$ to $X$. So the arc between the nodes of the two triangles at the diagonal occurs in $\partial E_a$ and $\partial E_b$ with opposite orientations. Likewise, let $t$ be the triangle that contains the side $(i,i+1)$. The arc $[y_{i+1},q_t]$ occurs in $\partial E_i$, and its reverse is the last arc of $\partial E_{i+1}$. Therefore $\partial\big(\sum_iE_i\big)=\sum_i[y_i,y_{i+1}]=B$, and the chain $\sum_i(E_i+\iota E_i)$ has boundary $B+\iota B$. This holds for every choice of the signs of the nodes.

\textbf{(e) Averaging.} The edges of all the triangles above, for all choices of the signs of the nodes, lie on finitely many great circles. We move the vertices of $Q$ by a small amount so that $Q$ misses these circles. If the motion is small enough, the crossings of $Q$ with the spheres $M_i$, their signs, and $\lk(Q,B+\iota B)$ do not change. For every choice of signs we now have
\[
\lk(Q,\,B+\iota B)=\sum_iI(Q,\,E_i+\iota E_i).
\]
We take the mean over all choices, that is, over independent uniformly distributed signs of the nodes.

\textbf{(f) The contribution of one crossing.} Let an edge $[p,q]$ of $Q$ cross $M_i$ in $x$, and let $\pi=+1$ or $-1$ be the sign of this crossing about $[y_i,y_{i+1}]$. By \eqref{eq:tau}, each triangle of $E_i$ contributes $e\,\tau(x)$, where $e$ and $\tau$ are taken with respect to the vertices of this triangle. By (e), all coordinates of $x$ that occur are nonzero.
\begin{itemize}[leftmargin=1.5em]
\item \emph{The first triangle.} Write $x=\alpha y_i+\beta y_{i+1}+\gamma q_1$. If $\tau(x)\ne0$, then $\tau(x)=\sgn\gamma$, and the contribution $e\sgn\gamma$ equals $\pi$ by consequence~\ref{cons:i} of Lemma~\ref{lem:zero}, for either sign of $q_1$. If $q_1$ is replaced by $-q_1$, then $\gamma$ changes its sign and $\alpha,\beta$ do not. So if $\alpha\beta>0$, exactly one of the two signs of $q_1$ gives $\tau(x)\ne0$, and the mean contribution is $\pi/2$. If $\alpha\beta<0$, it is $0$.
\item \emph{A triangle $(y_i,q_s,q_{s+1})$.} The signs of the last two coordinates of $x$ change independently with the signs of the two nodes, and the sign of the first coordinate does not change. So exactly one of the four choices gives $\tau(x)\ne0$, and the mean contribution is $+1/4$ or $-1/4$. There are $k_i-1\le2$ such triangles.
\end{itemize}
Hence the mean contribution of the crossing is at most $\frac12+\frac12=1$ if $\pi=+1$, and at most $0+\frac12=\frac12$ if $\pi=-1$. Summation over all crossings gives the theorem.
\end{proof}

\begin{remark}
The faces $E_i$ lie in the given spheres $M_i$ and are glued along a zigzag triangulation of an abstract $n$-gon whose corners are the spheres; the nodes are the triple points of the spheres, and only their signs are free. The proof averages the intersection number over these signs. By step~(f), the mean contribution of a single crossing is a multiple of $\frac14$ in $[-\frac12,1]$ at positive crossings and in $[-1,\frac12]$ at negative ones; exact computations found all four ends attained (Appendix~\ref{app:checks}). Random tests of the inequality of the theorem did not distinguish positive from negative crossings, but a search that decides the inequality for all $Q$ at once, and an explicit example, do (Remark~\ref{rem:signcontrol}).
\end{remark}

%% file: sec8-identity.tex
\section{An identity}\label{sec:identity}

Let $P=(a_i)$, $i$ mod $L$, and $R=(b_j)$, $j$ mod $L'$, be closed polygons with $L,L'\ge5$ such that any four of the $L+L'$ vertices are independent. Then every closed polygon with vertices among the $a_i$ is disjoint from every closed polygon with vertices among the $b_j$, and from its antipode. Put
\[
P_1=\sum_i[a_i,a_{i+1}],\qquad P_2=\sum_i[a_i,a_{i+2}],\qquad R_1=\sum_j[b_j,b_{j+1}],\qquad R_2=\sum_j[b_j,b_{j+2}],
\]
and write $\widetilde C:=C+\iota C$ for a $1$-cycle $C$. Let $K_j=\spn(b_j,b_{j+1},b_{j+2})$. For a crossing of an edge with $K_j$ let $\alpha,\beta,\gamma$ be the coordinates of the crossing point in the basis $b_j,b_{j+1},b_{j+2}$, let $e$ be the direction with respect to this basis, and let $\tau$ be as in Section~\ref{ssec:conventions}. By Lemma~\ref{lem:zero} all these coordinates are nonzero. Write $\mathbf 1[\cdots]$ for the indicator of a condition, and put
\[
S(P,R)=\sum_j\Big\{\sum_{\substack{\text{crossings of}\\ P_1\text{ with }K_j}}e\big(2\cdot\mathbf 1[\alpha\gamma<0]+2\tau\big)\ +\sum_{\substack{\text{crossings of}\\ P_2\text{ with }K_j}}e\,\tau\Big\}.
\]

\begin{lemma}\label{lem:identity}
Let $x=\lk(P_1,\iota R_1)$. Then
\[
S(P,R)+S(R,P)=16x-\lk\big(P_2,\widetilde{R_2}\big)-\lk\big(R_2,\widetilde{P_2}\big).
\]
\end{lemma}

\begin{proof}
\emph{The terms with $\tau$.} We have $\sum_j\partial T(b_j,b_{j+1},b_{j+2})=2R_1-R_2$. By \eqref{eq:tau}, the sum of $e\,\tau$ over all crossings of $Q$ with the spheres $K_j$ is $\lk\big(Q,\,2\widetilde{R_1}-\widetilde{R_2}\big)$, both for $Q=P_1$ and for $Q=P_2$.

\emph{The terms with the indicator.} Write $a,b,c$ for $b_j,b_{j+1},b_{j+2}$, and orient $K_j$ so that $(a,b,c)$ is positive. The region $\{\alpha>0>\gamma\}$ of $K_j$ consists of a part with $\beta>0$ and a part with $\beta<0$, and with this orientation it is the chain
\[
\Lambda=-T(a,b,-c)+T(a,-b,-c).
\]
The antipodal map of the great $2$-sphere $K_j\cap\Sph$ reverses its orientation, so the region $\{\alpha<0<\gamma\}$ with the same orientation is the chain $-\iota\Lambda$. (In crossing terms: the directions with respect to $(-a,-b,c)$ and $(-a,b,c)$ are $+e$ and $-e$, so $-\iota\Lambda=T(-a,-b,c)-T(-a,b,c)$ contributes $+e$ on $\{\alpha<0<\gamma\}$.) So for $U_j:=\Lambda-\iota\Lambda$ the number $I(P_1,U_j)$ is the sum of $e\,\mathbf 1[\alpha\gamma<0]$ over the crossings of $P_1$ with $K_j$. (Every arc that occurs in $\Lambda$ and $\iota\Lambda$ joins two of the points $\pm a,\pm b,\pm c$, and $P_1$ misses it, since a common point would give a nontrivial linear relation among at most four of the $L+L'$ vertices.) The boundary of $\Lambda$ is
\[
\partial\Lambda=-[a,b]-[b,-c]+[a,-c]+[a,-b]+[-b,-c]-[a,-c]=-[a,b]+\iota[b,c]+[a,-b]-[b,-c],
\]
and therefore
\[
\partial U_j=\big(\iota[a,b]-[a,b]\big)+\big(\iota[b,c]-[b,c]\big)+\big([a,-b]-[-a,b]\big)-\big([b,-c]-[-b,c]\big).
\]
In the sum over $j$ the last two groups cancel, because the last group for $j$ is the negative of the third group for $j+1$. The first two groups give $\sum_j\partial U_j=2(\iota R_1-R_1)$.

\emph{Conclusion.} Let $s=\lk(P_1,R_1)$. Then
\begin{align*}
S(P,R)&=4(x-s)+2\lk\big(P_1,\,2\widetilde{R_1}-\widetilde{R_2}\big)+\lk\big(P_2,\,2\widetilde{R_1}-\widetilde{R_2}\big)\\
&=4(x-s)+4(s+x)-2\lk\big(P_1,\widetilde{R_2}\big)+2\lk\big(P_2,\widetilde{R_1}\big)-\lk\big(P_2,\widetilde{R_2}\big)\\
&=8x-2\lk\big(P_1,\widetilde{R_2}\big)+2\lk\big(P_2,\widetilde{R_1}\big)-\lk\big(P_2,\widetilde{R_2}\big).
\end{align*}
Now exchange $P$ and $R$. We have $\lk(R_1,\iota P_1)=\lk(\iota R_1,P_1)=x$. For all disjoint cycles $C,D$ with $C$ disjoint from $\iota D$ we also have $\lk(C,\widetilde D)=\lk(D,\widetilde C)$, by the invariance under $\iota$ and the symmetry of $\lk$. Hence
\[
S(R,P)=8x-2\lk\big(P_2,\widetilde{R_1}\big)+2\lk\big(P_1,\widetilde{R_2}\big)-\lk\big(R_2,\widetilde{P_2}\big),
\]
and the middle terms cancel in the sum $S(P,R)+S(R,P)$.
\end{proof}

\begin{remark}
In each sphere $K_j$ the great circles of $[b_j,b_{j+1}]$ and $[b_{j+1},b_{j+2}]$ (where $\gamma=0$ and $\alpha=0$) cut four lunes with corners $\pm b_{j+1}$; $U_j$ is the pair of opposite lunes on which $\alpha\gamma<0$, the two that contain neither the corner triangle $T(b_j,b_{j+1},b_{j+2})$ nor its antipode. Lune chains of this kind were used before in \add{n4-stick-link-quarter}, Lemma~43.6, and \add{n4-self-lune-9-64}. The sign $\sum_j\partial U_j=2(\iota R_1-R_1)$, and not its negative, was re-derived separately in the two reviews of the first complete text (that text stated the opposite sign in an inline expression in one sentence of the explanatory prose, next to the correct displayed formula; Appendix~\ref{app:checks}).
\end{remark}

%% file: sec9-twotriple.tex
\section{The two-triple inequality}\label{sec:twotriple}

Let $a,b,c,u,v,w$ be six vectors in $\R^4$, any four of them independent. Put
\begin{itemize}[leftmargin=1.5em]
\item $k=(k_u,k_v,k_w)$ with $k_p=\chi(a,b,c,p)$;
\item $l=(l_a,l_b,l_c)$ with $l_p=\chi(u,v,w,p)$;
\item $M$ the $3\times3$ matrix of signs $M[E,C]=\chi(E,C)$ with rows $E=ab,bc,ac$ and columns $C=uv,vw,uw$.
\end{itemize}
A column $C$ of $M$ is written $(x,y,z)=(M[ab,C],M[bc,C],M[ac,C])$, with an index $C$ where necessary. The number $f(k;M)$ is the sum of the following three terms. Here $\alpha,\beta,\gamma,e,\tau$ refer to crossings with $\spn(a,b,c)$ in the basis $a,b,c$.
\begin{enumerate}[label=\arabic*.]
\item Each of the edges $[u,v]$ and $[v,w]$ that crosses $\spn(a,b,c)$ contributes $\frac12e\big(2\cdot\mathbf 1[\alpha\gamma<0]+2\tau\big)$.
\item If $[u,w]$ crosses $\spn(a,b,c)$, it contributes $e\tau+1$ if the crossing is positive about $[a,c]$, and $e\tau+\frac12$ if it is negative about $[a,c]$.
\item The third term is $\varphi_{vw}-\varphi_{uv}$. Here $\varphi_{pq}=-d/2$ if $k_p=k_q=d$ and the column $pq$ of $M$ satisfies $z=+$ and not $(x=y=+)$, and $\varphi_{pq}=0$ otherwise.
\end{enumerate}
By Lemma~\ref{lem:zero} we have $\sgn\alpha=e\,y$, $\sgn\beta=-e\,z$ and $\sgn\gamma=e\,x$ at a crossing of the edge $C$, and the crossing is positive about $[a,c]$ iff $z=+$. In particular $\tau\ne0$ iff $x=y=-z$, and then $e\tau=x$. We introduce
\begin{itemize}[leftmargin=1.5em]
\item $\varepsilon_C(e)=e$ if $x\ne y$; $=x$ if $x=y=-z$; $=0$ if $x=y=z$;
\item $\mathbf 1^*_C=1$ if $z=+$ and not $(x=y=+)$, and $\mathbf 1^*_C=0$ otherwise;
\item $\sigma$, computed from the column $uw$: if $z=+$, then $\sigma=0$ for $x=y=-$ and $\sigma=1$ otherwise; if $z=-$, then $\sigma=\frac32$ for $x=y=+$ and $\sigma=\frac12$ otherwise.
\end{itemize}
The first term for a crossing of $C$ in direction $e$ is $\varepsilon_C(e)$, and the second term is $\sigma$. The direction of a crossing of $[p,q]$ is $k_q$. So for $d=+1$ or $-1$ we get
\begin{align*}
&\text{(F0)}\quad k=(d,d,d):&& f=\tfrac d2\big(\mathbf 1^*_{uv}-\mathbf 1^*_{vw}\big);\\
&\text{(F1)}\quad k=(d,-d,d):&& f=\varepsilon_{uv}(-d)+\varepsilon_{vw}(d);\\
&\text{(F2)}\quad k=(d,d,-d):&& f=\tfrac d2\mathbf 1^*_{uv}+\varepsilon_{vw}(-d)+\sigma;\\
&\text{(F3)}\quad k=(d,-d,-d):&& f=\varepsilon_{uv}(-d)+\tfrac d2\mathbf 1^*_{vw}+\sigma.
\end{align*}
The number $f(l;M^{\mathsf T})$ is defined by the same expressions with the two triples exchanged. The columns of $M^{\mathsf T}$ are $ab,bc,ac$, and $ac$ takes the role of the column $uw$.

\begin{proposition}\label{prop:twotriple}
$f(k;M)+f(l;M^{\mathsf T})\le4$.
\end{proposition}

\emph{Relations.} The three-term Grassmann--Pl\"ucker relation for a pair $E=ab$, $bc$ or $ac$ and the other four vectors is a vanishing sum of three nonzero products (Section~\ref{ssec:chirotopes}). It gives the following statement.
\begin{itemize}[leftmargin=3em]
\item[\textbf{(R)}] For every row $E$ of $M$, the three signs $k_u M[E,vw]$, $-k_v M[E,uw]$, $k_w M[E,uv]$ are not all equal.
\end{itemize}
In the same way we obtain:
\begin{itemize}[leftmargin=3em]
\item[\textbf{(R$'$)}] For every column $C$ of $M$, the three signs $l_a M[bc,C]$, $-l_b M[ac,C]$, $l_c M[ab,C]$ are not all equal.
\end{itemize}

\emph{Symmetries.} The \emph{exchange} of the two triples maps $(k,l,M)$ to $(l,k,M^{\mathsf T})$. It exchanges (R) and (R$'$) and the two summands of the proposition. The \emph{reversal} of both triples, $(a,b,c,u,v,w)\mapsto(c,b,a,w,v,u)$, maps $k$ to $(-k_w,-k_v,-k_u)$ and $l$ to $(-l_c,-l_b,-l_a)$, and it exchanges the rows $ab$, $bc$ and the columns $uv$, $vw$ of $M$. The quantities $\varepsilon_C$, $\mathbf 1^*_C$ and $\sigma$ are symmetric in $x$ and $y$. So reversal exchanges (F2) and (F3), preserves the values $f(k;M)$ and $f(l;M^{\mathsf T})$, and preserves (R) and (R$'$).

\begin{proof}[Proof of Proposition~\ref{prop:twotriple}]
\textbf{Step 1: When is $f(k;M)>2$?} In the case (F0) we have $f\le\frac12$, and in the case (F1) we have $f\le2$. By reversal we may therefore assume that $k=(d,d,-d)$.

\emph{Case $d=+$.} Here $f=\frac12\mathbf 1^*_{uv}+\varepsilon_{vw}(-)+\sigma$.
\begin{itemize}[leftmargin=1.5em]
\item If $\sigma\le\frac12$, then $f\le2$.
\item If $\sigma=1$, then $z_{uw}=+$, and $f>2$ forces $\mathbf 1^*_{uv}=1$ and $\varepsilon_{vw}(-)=1$. Hence $z_{uv}=+$ and $vw=(+,+,-)$. The three signs in (R) for the row $ac$ are then $(-,-,-)$, which is impossible.
\item If $\sigma=\frac32$, then $uw=(+,+,-)$, and $f>2$ forces $\varepsilon_{vw}(-)=1$, that is, $vw=(+,+,-)$.
\end{itemize}

\emph{Case $d=-$.} Here $f=-\frac12\mathbf 1^*_{uv}+\varepsilon_{vw}(+)+\sigma$. So $f>2$ forces $\sigma=\frac32$, $\varepsilon_{vw}(+)=1$ and $\mathbf 1^*_{uv}=0$. Hence $uw=(+,+,-)$, and either $vw=(+,+,-)$ or $x_{vw}\ne y_{vw}$. Suppose that $x_{vw}\ne y_{vw}$. Relation (R) says that the signs $-M[E,vw]$, $M[E,uw]$, $M[E,uv]$ are not all equal. For $E=ab$ and $E=bc$ we have $M[E,uw]=+$, so $M[E,vw]=-$ implies $M[E,uv]=-$. One of $x_{vw},y_{vw}$ is $-$, so $x_{uv}$ and $y_{uv}$ are not both $+$. Together with $\mathbf 1^*_{uv}=0$ this gives $z_{uv}=-$. For $E=ac$ we have $M[E,uw]=-$, so $z_{vw}=+$ would imply $z_{uv}=+$. Hence $z_{vw}=-$.

Consequently, up to reversal, $f(k;M)>2$ is possible only in the following two types.
\begin{description}[leftmargin=1.5em,style=nextline]
\item[Type I] $uw=vw=(+,+,-)$, and $uv=(x,y,z)$ is arbitrary.
\item[Type II] $uw=(+,+,-)$, and either $vw=(+,-,-)$ and $uv=(x,-,-)$, or $vw=(-,+,-)$ and $uv=(-,y,-)$.
\end{description}
In both types, for every $k$, we have $f(k;M)\le3$ by (F0)--(F3). In both types $z_{vw}=-$, so $\mathbf 1^*_{vw}=0$ and the value in (F3) is at most $\frac52$. If $\mathbf 1^*_{uv}=0$, the value in (F2) is at most $\frac52$ as well. In Type~II we have $z_{uv}=-$ and hence $\mathbf 1^*_{uv}=0$. Thus
\[
f(k;M)\le3\ \text{in Type I},\qquad f(k;M)\le\tfrac52\ \text{in Type I if }\mathbf 1^*_{uv}=0,\qquad f(k;M)\le\tfrac52\ \text{in Type II}.
\]

\textbf{Step 2: Bounds for $f(l;M^{\mathsf T})$ in these types.} In (F0)--(F3) for $f(l;M^{\mathsf T})$, the columns $ab,bc,ac$ of $M^{\mathsf T}$ replace $uv,vw,uw$, and $d$ is the first entry of $l$.

\emph{Type I.} The columns of $M^{\mathsf T}$ are $ab=(x,+,+)$, $bc=(y,+,+)$, $ac=(z,-,-)$. Hence $\sigma=\frac12$, $\varepsilon_{ab}(e)=e\,\mathbf 1[x=-]$, $\mathbf 1^*_{ab}=\mathbf 1[x=-]$, $\varepsilon_{bc}(e)=e\,\mathbf 1[y=-]$, and $\mathbf 1^*_{bc}=\mathbf 1[y=-]$.
\begin{itemize}[leftmargin=1.5em]
\item (F0): $f\le\frac12$.
\item (F1): $f=d\big(\mathbf 1[y=-]-\mathbf 1[x=-]\big)\le1$.
\item (F2): $f=\frac d2\mathbf 1[x=-]-d\,\mathbf 1[y=-]+\frac12$. This is at most $1$ except for $d=-$, $x=+$, $y=-$, where it is $\frac32$. In the exceptional case $l=(-,-,+)$, and the three signs in (R$'$) for the column $uv$ are $(-y,z,x)=(+,z,+)$, so $z=-$.
\item (F3): $f=-d\,\mathbf 1[x=-]+\frac d2\mathbf 1[y=-]+\frac12$. This is at most $1$ except for $d=-$, $x=-$, $y=+$, where it is $\frac32$. In the exceptional case $l=(-,+,+)$, and the three signs in (R$'$) for the column $uv$ are $(-y,-z,x)=(-,-z,-)$, so $z=-$.
\end{itemize}
So $f(l;M^{\mathsf T})\le\frac32$, and $f(l;M^{\mathsf T})\le1$ if $z=+$. If $\mathbf 1^*_{uv}=1$, then $z=+$ and $f(k;M)+f(l;M^{\mathsf T})\le3+1=4$. If $\mathbf 1^*_{uv}=0$, then $f(k;M)+f(l;M^{\mathsf T})\le\frac52+\frac32=4$.

\emph{Type II with $vw=(+,-,-)$ and $uv=(x,-,-)$.} The columns of $M^{\mathsf T}$ are $ab=(x,+,+)$, $bc=(-,-,+)$, $ac=(-,-,-)$. Hence $\sigma=\frac12$, $\varepsilon_{bc}=-1$ for both directions, $\mathbf 1^*_{bc}=1$, $\varepsilon_{ab}(e)=e\,\mathbf 1[x=-]$, and $\mathbf 1^*_{ab}=\mathbf 1[x=-]$.
\begin{itemize}[leftmargin=1.5em]
\item (F0): $f\le\frac12$.
\item (F1): $f\le1-1=0$.
\item (F2): $f\le\frac12-1+\frac12=0$.
\item (F3): $f=-d\,\mathbf 1[x=-]+\frac d2+\frac12\le1$.
\end{itemize}

\emph{Type II with $vw=(-,+,-)$ and $uv=(-,y,-)$.} The columns of $M^{\mathsf T}$ are $ab=(-,-,+)$, $bc=(y,+,+)$, $ac=(-,-,-)$. Hence $\sigma=\frac12$, $\varepsilon_{ab}=-1$ for both directions, $\mathbf 1^*_{ab}=1$, $\varepsilon_{bc}(e)=e\,\mathbf 1[y=-]$, and $\mathbf 1^*_{bc}=\mathbf 1[y=-]$.
\begin{itemize}[leftmargin=1.5em]
\item (F0): $f\le\frac12$.
\item (F1): $f\le-1+1=0$.
\item (F2): $f=\frac d2-d\,\mathbf 1[y=-]+\frac12\le1$.
\item (F3): $f\le-1+\frac12+\frac12=0$.
\end{itemize}
So in Type II we have $f(k;M)+f(l;M^{\mathsf T})\le\frac52+1<4$.

\textbf{Step 3: Conclusion.} If $f(k;M)\le2$ and $f(l;M^{\mathsf T})\le2$, there is nothing to prove. Otherwise we may assume, by the exchange, that $f(k;M)>2$. By Step~1 we are, after a reversal if necessary, in Type~I or Type~II, and Step~2 gives the claim.
\end{proof}

\begin{remark}[computer confirmation]\label{rem:enum}
The proof above uses no computer. It was confirmed by exhaustive enumeration in three of the reviews, each with its own code (Appendix~\ref{app:checks}). Of the $2^{15}$ sign maps on the fifteen $4$-subsets of $\{a,b,c,u,v,w\}$, exactly $3{,}840$ satisfy all fifteen three-term Grassmann--Pl\"ucker relations, and on these the maximum of $f(k;M)+f(l;M^{\mathsf T})$ is exactly $4$, attained $92$ times. With only the six relations used above, (R) and (R$'$), there are $6{,}528$ sign maps and the maximum is still $4$ (attained $116$ times). The controls show that every ingredient matters: without the term $\varphi_{vw}-\varphi_{uv}$, or with the weights of positive and negative crossings in term~2 exchanged, the maximum becomes $5$. (The enumeration and both controls were re-run with separate code when the text was prepared for this paper, and again in a review of the text of this paper, with the same numbers.) All $3{,}840$ sign maps occur for real vectors: by the characterisation recalled in Section~\ref{ssec:chirotopes} they are uniform rank-$4$ chirotopes, uniform rank-$4$ chirotopes on six elements are dual to uniform rank-$2$ chirotopes, duality preserves realisability, and every rank-$2$ oriented matroid is realisable \cite{blswz1999}, and indeed $3{,}840=5!\cdot2^5$ is the number of uniform rank-$2$ chirotopes on six labels; one review also confirmed this by sampling. Nothing in the proof depends on it. One review observed that the bound even decouples: for each of the $512$ matrices $M$, $\max_kf(k;M)+\max_lf(l;M^{\mathsf T})\le4$ under (R) and (R$'$).
\end{remark}

%% file: sec10-proofs.tex
\section{Proof of the main theorem and its corollaries}\label{sec:proofs}

\subsection{Proof of Theorem~\ref{thm:main}}\label{ssec:mainproof}

\emph{Reduction to general position.} If $L<5$ or $L'<5$, replace $P$ and $Q$ by the polygons that run twice through them. These have $2L\ge6$ and $2L'\ge6$ vertices, and the linking number of the first with the antipode of the second is $4\lk(P,-Q)$. So both sides of the claimed inequality are multiplied by $4$, and we may assume that $L,L'\ge5$, where vertices may now coincide. The compact sets $P$ and $-Q$ are disjoint, and consecutive vertices are not antipodal, so the short arcs depend continuously on their ends. Hence a sufficiently small motion of the $L+L'$ vertices keeps $P$ and $-Q$ disjoint throughout and does not change $\lk(P,-Q)$. We may therefore assume that any four of the $L+L'$ vertices are independent. Then Section~\ref{sec:identity} applies to $P$ and $R:=Q$, with $x=\lk(P_1,\iota R_1)=\lk(P,-Q)$.

\emph{Application of Theorem~\ref{thm:Z}.} The cycle $R_2$ consists of the $L'$ edges $[b_j,b_{j+2}]$. It is one closed polygon with $L'$ vertices if $L'$ is odd, and it consists of two closed polygons with $L'/2\ge3$ vertices each if $L'$ is even. The great sphere $K_j$ contains $[b_j,b_{j+2}]$. In the same way, $P_2$ consists of one or two closed polygons. Because any four of the vertices are independent, the hypotheses of Theorem~\ref{thm:Z} are satisfied for each component of $R_2$, with the corresponding spheres $K_j$, and each component of $P_2$. If $L'$ is odd (possible only when $L'\ge5$ and no doubling was made), the spheres $K_j$ are not in the position \ref{tilt:1} of Theorem~\ref{thm:Z}, since $b_{j+2}$ lies on $K_j$, $K_{j+1}$ and $K_{j+2}$; step~(a) of that proof (tilting) is what is used then. The same holds, with the spheres through three consecutive vertices of $P$, for odd $L$ in the second inequality below. By the additivity of $\lk$ we obtain $\lk(P_2,\widetilde{R_2})\le Z(P,R)$, where $Z(P,R)$ is the number of pairs of an edge of $P_2$ and an index $j$ for which the edge crosses $K_j$ positively about $[b_j,b_{j+2}]$, plus half the number of pairs for which it crosses $K_j$ negatively about $[b_j,b_{j+2}]$. Likewise $\lk(R_2,\widetilde{P_2})\le Z(R,P)$.

\emph{Summation.} For each of the $LL'$ pairs $(i,j)$ we apply Proposition~\ref{prop:twotriple} to $(a,b,c)=(b_j,b_{j+1},b_{j+2})$ and $(u,v,w)=(a_i,a_{i+1},a_{i+2})$. Fix $j$. Each edge of $P_1$ occurs in two of the triples $(u,v,w)$, once as $[u,v]$ and once as $[v,w]$, each time with the weight $\frac12$. Each edge of $P_2$ occurs once, as $[u,w]$. The value $\varphi_{pq}$ depends, for fixed $j$, only on the pair $(p,q)$, so the sum over $i$ of the terms $\varphi_{vw}-\varphi_{uv}$ is a cyclic telescoping sum and vanishes. Hence the sum of $f(k;M)$ over all pairs $(i,j)$ is $S(P,R)+Z(P,R)$. With the roles of $P$ and $R$ exchanged, the sum of $f(l;M^{\mathsf T})$ over all pairs $(i,j)$ is $S(R,P)+Z(R,P)$. By Lemma~\ref{lem:identity}, Theorem~\ref{thm:Z} and Proposition~\ref{prop:twotriple},
\begin{align*}
16x&=S(P,R)+S(R,P)+\lk\big(P_2,\widetilde{R_2}\big)+\lk\big(R_2,\widetilde{P_2}\big)\\
&\le S(P,R)+Z(P,R)+S(R,P)+Z(R,P)\ \le\ 4LL'.
\end{align*}
So $x\le LL'/4$. A reflection $\rho$ of $\R^4$ commutes with $\iota$ and changes the sign of the linking number. The same bound for $\rho(P)$ and $\rho(Q)$ therefore gives $-x\le LL'/4$.\qed

\begin{remark}[what the checks can and cannot see]\label{rem:signcontrol}
The proof rests on one sign convention, the distinction between crossings that are positive and negative about an arc: Proposition~\ref{prop:twotriple} fails (maximum $5$) if the two are exchanged in term~2 (Remark~\ref{rem:enum}). In Theorem~\ref{thm:Z} itself, random polygon pairs do not violate the version with $N_i^+$ and $N_i^-$ exchanged, but that version is false: searches that decide the inequality for all $Q$ at once find violations (Appendix~\ref{app:checks}), and here is an explicit example. Let $B$ be the pentagon with the vertices $y_0,\dots,y_4$, in this order,
\[
(-2,3,2,-2),\ (0,2,-1,-3),\ (-3,-2,2,-2),\ (-2,2,-3,3),\ (3,-1,-2,1),
\]
let $M_i=\spn(y_i,y_{i+1},c_i)$ with
\[
c_0,\dots,c_4=(-3,1,1,3),\ (2,-3,0,-2),\ (-3,-2,0,-1),\ (0,0,-1,-2),\ (2,2,-3,-2),
\]
and let $Q$ be the octagon with the vertices, in this order,
\begin{gather*}
(-1,2,0,-2),\ (1,0,0,0),\ (0,2,-1,2),\ (1,0,-2,1),\\
(1,-3,0,3),\ (-2,1,0,1),\ (1,-1,0,-1),\ (-1,0,2,-1).
\end{gather*}
All hypotheses of Theorem~\ref{thm:Z} hold (any four vertices of $B$ are independent, $Q$ is disjoint from $B$ and $\iota B$, no vertex of $Q$ lies on a sphere $M_i$, and $\det(p,q,y_i,y_{i+1})\ne0$ at each crossing). $Q$ crosses each $M_i$ twice, always positively about $[y_i,y_{i+1}]$, so $\sum_iN_i^+=10$ and $\sum_iN_i^-=0$, and $\lk(Q,B+\iota B)=6$ (computed exactly from cone $2$-chains as in Section~\ref{ssec:conventions} and by the cone formula of Proposition~\ref{prop:linkingform}, and numerically by Gauss's integral; Proposition~\ref{prop:linkingform} is stated for points in general position, which fails here, since $Q$ has the two antipodal vertices $(1,0,-2,1)$ and $(-1,0,2,-1)$, but its proof uses only that the four end vectors of every edge of $Q$ and every edge of $B$ or $\iota B$ are independent, which holds here; alternatively, a small generic perturbation of $Q$ gives general position and changes neither $\lk$ nor the crossings). Theorem~\ref{thm:Z} gives $6\le10$; with $N_i^+$ and $N_i^-$ exchanged the bound would be $5<6$. The convention can also be seen crossing by crossing: $\lk(Q,B+\iota B)$ is the sum of the mean contributions of step~(f), which lie in $[-\frac12,1]$ at positive and in $[-1,\frac12]$ at negative crossings by that step; exact tests confirm the sum and attain all four ends. The inequality of Theorem~\ref{thm:Z} has much slack on random polygons; searches come closer to equality. Who made these checks, and on how many cases, is recorded in Appendix~\ref{app:checks}.
\end{remark}

\subsection{Proofs of the corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
Part (a) is Theorem~\ref{thm:main} for $P=Q=G$.

For part (b), indices are taken mod $V$. By Gale's evenness condition \cite[Theorem~3]{gale1963} the facets of $C(V,4)$, with its vertices numbered in the cyclic order, are exactly the sets $\{i,i+1,j,j+1\}$ for which $\{i,i+1\}$ and $\{j,j+1\}$ are disjoint. The hypothesis is that $\det(C_i,C_{i+1},C_j,C_{j+1})\ne0$ for all these sets. The vertex map is extended linearly to the facets, and $\deg$ is the degree of the resulting map from the boundary of $C(V,4)$ to $\R^4\setminus\{0\}$, which is homotopy equivalent to $\Sph$. Two consecutive vectors $C_i,C_{i+1}$ belong to a facet, so they are independent. Let $G$ be the closed geodesic polygon with the vertices $C_i/|C_i|$.

The polygons $G$ and $-G$ are disjoint. Indeed, a common point of the $i$-th edge of $G$ and the $j$-th edge of $-G$ gives a nontrivial linear relation with nonnegative coefficients between $C_i,C_{i+1},C_j,C_{j+1}$. If some of the indices coincide, the coefficients of equal vectors are added, and the relation remains nontrivial. The different vectors in it are two or three consecutive ones or the four vectors of a facet. In each case they belong to a common facet, because $\{i,i+1,i+2,i+3\}$ is a facet, so they are independent. This is a contradiction.

We now use Theorem~\ref{thm:linking} (Theorem~6.1 of Paper~1 and Theorem~L of \add{n4-linking}; the topological core is due to Julia Viro \cite{viroJ2007}), whose proof is written out in Section~\ref{sec:linking} for vertex maps with nonzero facet minors, that is, under exactly the present hypothesis: $\deg=\frac12\lk(G,-G)$, with $G=\Gamma$. (So no reduction to maps with all $4\times4$ minors nonzero is needed.) By part (a), $|\deg|\le V^2/8$. Since $\deg$ is an integer, $|\deg|\le\lfloor V^2/8\rfloor$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:R3}]
Central projection identifies $\R^3$ with an open hemisphere of $\Sph$ and maps segments to short geodesic arcs. So it maps the two polygons to disjoint geodesic polygons $P$ and $Q$ with $m$ and $n$ vertices, and it preserves the absolute value of the linking number. We have $Q=-(-Q)$. Theorem~\ref{thm:main} for the polygons $P$ and $-Q$ gives $|\lk(P,Q)|\le mn/4$.
\end{proof}

\begin{remark}\label{rem:stickroute}
Corollary~\ref{cor:R3} was first proved in \add{n4-stick-link-quarter} (Addendum~43, Theorem~43.1) by another route, the double-wedge identity: twice the linking number of two polygons in $\R^3$ is the signed number of crossings of one polygon with the double wedges at the vertices of the other. That route gives the slightly sharper $|\lk|\le\frac12\min(\lfloor m/2\rfloor n,\,m\lfloor n/2\rfloor)$, and in general position $|\lk|\le\frac14$ of the number of pairs (edge of one polygon, vertex plane of the other) that cross. It does not extend to $\lk(P,-Q)$ on $\Sph$, which is what Corollary~\ref{cor:main} needs; on $\Sph$ it bounds only $\lk(P,Q)-\lk(P,-Q)$ (\add{n4-stick-link-quarter}, Theorem~43.5).
\end{remark}

\subsection{Sharpness, and Bihan's question for cyclic polytopes}

\begin{proposition}[derived here from {\add{n4-small-polygon-linking}, Theorem~42.1}]\label{prop:sharp}
The constant $\frac14$ in Theorem~\ref{thm:main} and in Corollary~\ref{cor:R3} cannot be lowered: for every $n\ge3$ there are a closed geodesic quadrilateral $P$ and a closed geodesic $n$-gon $Q$ on $\Sph$ with $P\cap(-Q)=\emptyset$ and $|\lk(P,-Q)|=n-1$, against the bound $LL'/4=n$.
\end{proposition}

\begin{proof}
By \add{n4-small-polygon-linking}, Theorem~42.1, a quadrilateral and a closed polygon with $n$ edges in $\R^3$ link at most $n-1$ times, and exactly $n-1$ times for suitable polygons, for every $n\ge3$; this sharpens the case $m=4$ of Corollary~\ref{cor:R3} by one, and shows that its constant is approached: $(n-1)/n\to1$. Central projection, as in the proof of Corollary~\ref{cor:R3}, maps such a pair to geodesic polygons $P$ and $Q'$ on $\Sph$ with $|\lk(P,Q')|=n-1$; put $Q=-Q'$.
\end{proof}

\begin{example}[an explicit pair for odd $n$; the construction of {\add{n4-small-polygon-linking}, Theorem~42.1}, made explicit here]\label{ex:star}
For odd $n\ge3$ the pairs of Proposition~\ref{prop:sharp} can be written down. Let $w=(n-1)/2$, and let $Q$ be the star polygon $\{n/w\}$ of radius $1$ in the plane $z=0$ of $\R^3$, with the vertices $q_k=(\cos(2\pi kw/n),\sin(2\pi kw/n),0)$, $k=0,\dots,n-1$, in this order. Let $P$ be the quadrilateral $ABCD$ with
\[
A=(-2,\delta,1),\quad B=(2,\delta,-1),\quad C=(4,-\delta,1),\quad D=(-4,-\delta,-1),\qquad \delta=\tfrac1{2n}.
\]
Each edge of $P$ meets the plane $z=0$ once, at its midpoint: $AB$ and $CD$ at $(0,\pm\delta,0)$, downwards, and $BC$ and $DA$ at $(\pm3,0,0)$, upwards. Each edge of $Q$ is a chord over the angle $2\pi w/n=\pi-\pi/n$, at distance $\sin(\pi/2n)$ from the origin, so the edges bound a central regular $n$-gon of inradius $\sin(\pi/2n)>\frac1n>\delta$, around which $Q$ winds $w$ times. Hence $(0,\pm\delta,0)$ lie in that central region, where the winding number of $Q$ is $w$, and $(\pm3,0,0)$ lie outside the unit disc, where it is $0$; in particular $P$ and $Q$ are disjoint. With the $2$-chain in the plane bounded by $Q$ (each region counted with the winding number of $Q$), the intersection numbers give $\lk(P,Q)=-w-w+0+0=-(n-1)$, against $mn/4=n$; central projection gives a pair on $\Sph$ as in the proof of Proposition~\ref{prop:sharp}. (For $n\ge5$ the star polygon crosses itself in the plane; moving its vertices slightly off the plane makes it embedded without changing $\lk(P,Q)$, since $P$ and $Q$ are at positive distance, so a small motion keeps them disjoint. $P$ is embedded.) Any $\delta$ with $0<\delta<\sin(\pi/2n)$ gives the same value. The value $\lk(P,Q)=-(n-1)$ with $\delta=1/(2n)$ was recomputed in exact rational arithmetic for every odd $n$ from $3$ to $21$, by the drafting AI session (Appendix~\ref{app:checks}): from cones over $Q$ and over $P$ with random apices, from the winding numbers at the four crossing points, and on $\Sph$ from the cone formula of Proposition~\ref{prop:linkingform}, which gives $n-1$ for the polygons $P$ and $Q$ of Proposition~\ref{prop:sharp}. (Proposition~\ref{prop:linkingform} is stated for points in general position, which fails here, since the vertices of $Q$, lifted to $\R^4$ by $x\mapsto(x,1)$, all lie in the hyperplane where the third coordinate vanishes (so any four of them are dependent); but its proof uses only that the four end vectors of every edge of $P$ and every edge of $Q$ are independent, which holds here, as in Remark~\ref{rem:signcontrol}.) The condition $\delta<\sin(\pi/2n)$ is sufficient, not necessary: the value stays $-(n-1)$ as long as $(0,\pm\delta,0)$ lie in the central region, and drops when they leave it (control, for instance $\delta=1/10$ for $n=21$).
\end{example}

So the bound $|\lk(P,-Q)|\le LL'/4$ is sharp as $L'\to\infty$ with $L=4$. It is not attained in the tests: in one of the reviews, among $500$ pairs of unequal lengths, including hill-climbed ones, the largest value of $4|\lk(P,-Q)|/(LL')$ was $0.8964$ (and $0.9565$ for one of four larger pairs, with $(L,L')=(41,51)$), and no pair attained $\lfloor LL'/4\rfloor$.

\begin{corollary}[the constant for cyclic polytopes]\label{cor:kappa}
For every $V\ge5$,
\[
D(V)=\binom{\lfloor(V-1)/2\rfloor}2\ \le\ \Dmax(V)\ \le\ \Big\lfloor\frac{V^2}8\Big\rfloor .
\]
Hence $\lim_{V\to\infty}\Dmax(V)/V^2$ exists and equals $\kappa=\frac18$.
\end{corollary}

\begin{proof}
The lower bound is Theorem~\ref{thm:lower}, the upper bound Corollary~\ref{cor:main}(b). Since $D(V)=V^2/8-O(V)$, the ratio $\Dmax(V)/V^2$ tends to $1/8$.
\end{proof}

By Remark~\ref{rem:realise}, Corollary~\ref{cor:kappa} answers Bihan's question \cite{bihan2026descartes} asymptotically for the systems in four variables whose Newton polytope is combinatorially $C(N,4)$ with all exponents as vertices: the largest $|\deg F|$ is at most $\lfloor N^2/8\rfloor$, and at least $D(N)$. This settles only the cyclic family. Over all systems in four variables the question stays open: the constant is known only to lie between $\frac18$ and $\frac3{16}$ \eqref{eq:paper1}, and at $N=12$ a non-cyclic Newton polytope carries degree $11>\Dmax(12)=10$ (Section~\ref{ssec:results}, after Theorem~\ref{thm:B}).

\begin{remark}[the gap at fixed $V$]\label{rem:gapV}
At a fixed $V$ the bound is above $D(V)$ by
\[
\Big\lfloor\frac{V^2}8\Big\rfloor-D(V)\ \approx\ \begin{cases}\frac{V}2&V\text{ odd},\\[2pt] \frac{3V}4&V\text{ even}\end{cases}
\]
(exactly, $V^2/8-D(V)=(4V-3)/8$ for odd $V$ and $(6V-8)/8$ for even $V$). For instance:
\begin{center}
\begin{tabular}{c|ccccccc}
$V$ & 16 & 17 & 18 & 19 & 20 & 21 & 22\\\hline
$\lfloor V^2/8\rfloor$ & 32 & 36 & 40 & 45 & 50 & 55 & 60\\
$D(V)$ & 21 & 28 & 28 & 36 & 36 & 45 & 45
\end{tabular}
\end{center}
(the columns $V=16,17,18,20,22$ were also listed in one of the reviews). So the exact values of Theorem~\ref{thm:exact} are not implied by Corollary~\ref{cor:main}, and at $V=18,20,22,23$ the bounds $35$, $44$, $54$, $64$ of Corollary~\ref{cor:open18} remain the best known; from $V=24$ on, $\lfloor V^2/8\rfloor$ is the better bound. On the extremal maps the linking number $\lk(\Gamma,-\Gamma)=2D(V)$ is $V^2/4-V+\frac34$ for odd $V$ and $V^2/4-\frac32V+2$ for even $V$, so Theorem~\ref{thm:main} is sharp for $P=Q$ only in the constant.
\end{remark}

%% file: sec11-remarks.tex
\section{Remarks and open questions}\label{sec:remarks}

\subsection{History of the constant}\label{ssec:history}
Bihan's general bound gives $\Dmax(V)<V(V-3)/4$, the constant $\frac14$ \cite[Theorem~2]{bihan2026descartes}, and Paper~1 gives $\frac3{16}$ for all polytopes in four variables \eqref{eq:paper1}. For cyclic polytopes the constant was then lowered step by step in the addenda \cite{bearrepo}: by combinatorial arguments on the one-vertex staircase of \eqref{eq:onevertex} to $\frac16$ (pentagon blocks, Addendum~27, \add{n4-pentagon-blocks}), $\frac{23}{140}$ (heptagon blocks, Addendum~37, \add{n4-heptagon-blocks}) and $\frac3{20}$ (Addendum~38, \add{n4-heptagon-rate}, optimal for heptagon blocks with span-$1$ window bounds); and then, with linking-number identities for spherical polygons (via Theorem~\ref{thm:linking}, Addendum~4), to $\frac9{64}$ (lunes at the vertices of $\Gamma$, Addendum~44, \add{n4-self-lune-9-64}), $\frac{23}{168}$ (the skip polygon through every second vertex, Addendum~45, \add{n4-skip-planes-23-168}) and $(497-5\sqrt{265})/3072\approx0.13529$ (a shadow term from the crossings with one tilted great sphere, in place of the extra sphere of Addendum~45, Addendum~46, \add{n4-balanced-tilt}). By the quadratic-form theorem of \add{n4-two-polygon-bound} (Theorem~41.1; see Section~\ref{ssec:otherroutes}) each of these constants $c$ gives $\Dmax(V)\le cV^2$ for every $V$, without the lower-order terms of the original statements. All of them are superseded by Corollary~\ref{cor:main}, whose proof uses none of their machinery (lune identities, skip planes, shadow terms); the reductions of $\frac18$ to a single inequality made on the way, and the routes found to fail, are on record in the addenda. One of these routes is the page inequality $(P)$ of \add{n4-page-inequality}, which would have given $\frac18$ for even $V$; it is false for every constant, by cabling (\add{n4-page-inequality}, Theorem~47.15, update of 2026-12-20).

\subsection{Other routes, and the two-polygon bound}\label{ssec:otherroutes}
Theorem~\ref{thm:main} is the two-polygon bound $(B)$ posed in \add{n4-two-polygon-bound} (Addendum~41), there for polygons in general position with shared vertices allowed; it was known when one of the polygons has $3,4,5,6,7,8,10$ or $12$ edges (\add{n4-linking-bounds}, \add{n4-pentagon-chain}, \add{n4-small-polygon-linking}, Corollary~42.6, partly computer-assisted), and the smallest open pair was $(9,9)$. Addendum~41 also proved that the asymptotic constant is the supremum of an explicit quadratic form: for points $y_1,\dots,y_n\in\R^4$ in general position and a nonnegative circulation $\zeta$ on directed edges, $\deg(\zeta)=\frac12\zeta^{\mathsf T}M_u\zeta$ (with $M_u$ as in Section~\ref{ssec:linkingform}) does not depend on $u$, and
\[
\kappa=\sup\frac{\deg(\zeta)}{\|\zeta\|_1^2},\qquad \Dmax(V)\le\kappa V^2\ \text{ for every }V
\]
(\add{n4-two-polygon-bound}, Theorem~41.1), and that $(B)$ implies $\kappa\le\frac18$ (Proposition~41.3 there), hence $\kappa=\frac18$ with Theorem~\ref{thm:lower}. With Theorem~\ref{thm:main} this gives $\deg(\zeta)\le\frac18\|\zeta\|_1^2$ for every nonnegative circulation (derived here). Directly: write $\zeta=\sum_kw_kc_k$ with $w_k\ge0$ and directed simple cycles $c_k$ with $L_k$ edges, so that $\|\zeta\|_1=\sum_kw_kL_k$; a cycle with $L_k=2$ contributes nothing, because $M_u$ changes sign when either of its edges is reversed, and for the others Proposition~\ref{prop:linkingform} and Theorem~\ref{thm:main} give $2\deg(\zeta)=\sum_{k,l}w_kw_l\lk(c_k,-c_l)\le\sum_{k,l}w_kw_lL_kL_l/4\le\|\zeta\|_1^2/4$. But the quadratic form is no longer needed for the degree: Corollary~\ref{cor:main}(b) gives $\lfloor V^2/8\rfloor$ directly at every $V$.

The proof of Theorem~\ref{thm:main} came out of the search for the last step of the earlier method: Theorem~\ref{thm:Z} was found as a bound for the skip polygon, and the identity of Lemma~\ref{lem:identity} and Proposition~\ref{prop:twotriple} as the closed form of a six-point linear program into which Theorem~\ref{thm:Z} had been inserted. It never uses that the two polygons are copies of one polygon, which is why it proves $(B)$ and not only the degree bound.

\begin{remark}[projective stick knots]
In the language of J.~Viro \cite{viroJ2007}, $\lk(G,-G)$ is the self-linking coefficient of the null-homologous knot in $\R P^3$ covered by $G\cup-G$, up to the sign and normalisation conventions (not matched here). So, in the normalisation used here, Corollary~\ref{cor:main}(a) says: a null-homologous geodesic $V$-stick knot in $\R P^3$ has self-linking coefficient at most $V^2/4$ in absolute value. We found no such statement in the searches described in Section~\ref{ssec:litcheck}.
\end{remark}

\begin{remark}[simplicial maps to the boundary of the $4$-simplex; derived here]\label{rem:simplex}
Ryabichev \cite{ryabichev2025} and Basak, Gupta and Trivedi \cite{bgt2024} study simplicial maps from arbitrary triangulated spheres to the boundary of a simplex; for $3$-spheres see also the author's joint note with Q.~Wang \cite{bearwang2026} (\add{colourings-10}). For such maps from $\partial C(V,4)$ to the boundary of the $4$-simplex (for instance the periodic colouring of the cyclic polytope in Ryabichev's question \cite[Question~3]{ryabichev2025}, discussed in \cite{bearwang2026}), counting facets already gives more than Corollary~\ref{cor:main}(b). Such a map sends each of the $V(V-3)/2$ facets of $C(V,4)$ onto at most one of the five facets of the target, and $|\deg|$ is at most the number of facets mapped onto any one target facet; so $|\deg|\le V(V-3)/10<V^2/8$, and the corollary adds nothing there. (Such maps send $V>5$ vertices to five points, so some $4\times4$ minors vanish, and facets with two vertices of one colour have zero facet minors; they are vertex maps in the sense of Section~\ref{sec:setting} only after a perturbation.) Corollary~\ref{cor:main}(b) concerns arbitrary vertex maps into $\R^4$, for which $V^2/8$ is attained asymptotically (Corollary~\ref{cor:kappa}).
\end{remark}

\subsection{Stick links in the literature}\label{ssec:sticks}
Corollary~\ref{cor:R3} concerns two-component stick links: every link of two polygons with $m$ and $n$ sticks has $|\lk|\le mn/4$, and the constant $\frac14$ cannot be lowered (Proposition~\ref{prop:sharp}). In the literature we searched (not exhaustively; MathSciNet and zbMATH were not searched) we found no general bound below $mn/2$. Hsu \cite[Proposition~4.3.1]{hsu2014} shows $|\lk|<mn/2$, gives an informal proof of $\lfloor n/2\rfloor$ for a triangle, stated as a stick-number bound \cite[Proposition~4.1.1]{hsu2014}, and names an improvement by a factor $\frac12$ as the next goal \cite[\S4.3]{hsu2014}; Corollary~\ref{cor:R3} is that improvement, and \add{n4-small-polygon-linking}, Theorem~42.1, answers the question of \cite{hsu2014} for a quadrilateral. Hsu also notes, as a consequence of Jin's work \cite{jin1997}, that the ``doubles'' of the torus knots $T(p-1,p)$ have $s=2+2\sqrt{1+4\lk}$ sticks \cite[\S4.3]{hsu2014} (stated informally there); this gives $\lk\approx s^2/16$, that is about $mn/4$ for $m=n=s/2$ (our reading; Hsu does not write $mn/4$). The double-wedge identity of \add{n4-stick-link-quarter}, by which Corollary~\ref{cor:R3} was first proved, is a polygonal analogue of the two-curve linking formula of Montesinos Amilibia and Nu\~no Ballesteros \cite[Prop.~2.7]{mnb2000} (numbering of arXiv:math/9906015v1; stated there for a general vector field $\mu$ along the curve, of which the tangent field is a special case); in their introduction they recall that the self-linking number was introduced by C\u{a}lug\u{a}reanu and studied in more detail by Pohl \cite{pohl1968}. Banchoff \cite{banchoff1976} has a different two-polygon formula (Theorem~3 there: a sum over pairs of edges and of vertices of both polygons, with winding numbers of quadrilaterals) and a cross-tangent formula for the self-linking of one polygon (\S4 there). None of these gives a bound by the numbers of edges.

\subsection{Literature check}\label{ssec:litcheck}
We searched for bounds on linking numbers of polygons in terms of their numbers of edges, on $\Sph$, in $\R P^3$ and in $\R^3$, and for the constant $\frac18$ for the degree: web searches, and searches of arXiv and other paper databases, together with the shorter checks made for the addenda. MathSciNet and zbMATH were not searched. We found no statement of the bound $|\lk(P,-Q)|\le LL'/4$ on $\Sph$, of the bound $V^2/4$ for a polygon and its antipode, or of the constant $\frac18$. The closest result we found is Hsu's bound $|\lk|<mn/2$ in $\R^3$ \cite[Proposition~4.3.1]{hsu2014} (Section~\ref{ssec:sticks}). Beyond J.~Viro's identification of the degree of the secant map with a self-linking coefficient in $\R P^3$ \cite{viroJ2007} (Section~\ref{sec:linking}), we note three neighbouring topics, which we know only from the abstracts of the papers. Croke \cite{croke2002} bounds the volume of a Riemannian metric on $\Sph$ from below in terms of the length of the shortest closed curve that links its antipodal image. Mikhalkin and Orevkov \cite{mo2018framing} study real algebraic links in $\R P^3$ and show that the encomplexed writhe is maximal for a given degree and genus iff the self-linking number with respect to the osculating framing is maximal for the given degree (see also \cite{mo2019links}). Diao, Ernst and Janse van Rensburg \cite{dejvr2002} bound the linking number of two lattice polygons, and of smooth links of unit thickness, in terms of their lengths. None of these bounds a linking number by the numbers of edges of geodesic polygons. We do not claim more than this: we found no such statement in the searches described.

\subsection{Open questions}\label{ssec:open}
\begin{enumerate}[label=\arabic*.,leftmargin=1.5em]
\item \emph{The exact maximum.} Conjecture~\ref{conj:main}, $\Dmax(V)=D(V)$, is proved for $V\le17$ and $V=19,21$ (Theorem~\ref{thm:exact}); it is open for $V=18,20$ and every $V\ge22$. Corollary~\ref{cor:main} is above $D(V)$ by about $V/2$ for odd $V$ and $3V/4$ for even $V$ (Remark~\ref{rem:gapV}). Can the proof be refined to save the linear term? By Corollary~\ref{cor:removal}, it would suffice to do this for even $V$.

\item \emph{The two-polygon bound at fixed sizes.} What is the largest $|\lk(P,-Q)|$ for an $L$-gon and an $L'$-gon? For a quadrilateral it is $n-1$ in $\R^3$ (\add{n4-small-polygon-linking}, Theorem~42.1), against $LL'/4=n$; the tests of Section~\ref{sec:proofs} never reached $\lfloor LL'/4\rfloor$.
\item \emph{Other polytopes and spheres.} Nothing is claimed for $4$-polytopes that are not cyclic, where the degree is not the linking number of one polygon with its antipode; there Paper~1 gives the constant $\frac3{16}$. Over all systems in four variables the exact maximum is known for $k\le5$, that is $N\le10$: for $k\le2$ it is known (Bihan \cite{bihan2026descartes} records that the first open cases have $n,k\ge3$); for $k=3$ by duality from the case $n=3$ of Paper~1; $\mathcal D(4,4)=\{0,\dots,6\}$ (Paper~1, \cite[Theorem~7.1]{bear2026hexagon}, and \add{n4k4}) and $\mathcal D(4,5)=\{0,\dots,8\}$ (\add{n4k5}). The cases $k=4$ and $k=5$ are computer-assisted (DRUP proofs checked by the folders' own small RUP checkers, described for $k=5$ as not formally verified) and, like everything here about polynomial systems, rest on Bihan's degree formula \cite[Theorem~1.3]{bihan2026descartes}. The first open case is $k=6$, $N=11$.
 On simplicial $3$-spheres that are not polytopes, vertex maps of degree larger than $D(V)$ are known, for instance $13$ at $12$ vertices and $25$ at $16$ vertices, and an explicit polytope with $12$ vertices carries degree $11>D(12)$ (\add{n4-records}); all of these are still below $\lfloor V^2/8\rfloor$.
\item \emph{Higher dimensions.} Whether the method (faces in great spheres through the edges glued along a zigzag triangulation with random nodes, an exact chain identity, and a finite inequality for two local configurations) extends to the cyclic polytopes $C(V,2k)$, $k\ge3$, has not been examined.
\item \emph{The amplituhedron.} If the dictionary of Section~\ref{ssec:ahtt} is confirmed, the maximal-winding remark of Arkani-Hamed, Thomas and Trnka \cite{ahtt2018} for $m=4$ and $n=k+4$ is Conjecture~\ref{conj:main}. Corollary~\ref{cor:main} then gives that statement up to $O(V)$, that is, the asymptotic constant only; the exact maximal winding remains open beyond the values of Theorem~\ref{thm:exact}.
\end{enumerate}

%% file: appA.tex
\appendix
\section{Certificates, code and reviews}\label{app:certs}

All computations are in \cite{bearrepo}, one folder per addendum, with its code, logs, SHA-256 sums and the reports of the reviews (``batches''), each made by a separate AI agent (Claude); a \emph{write-up review} is a batch that reviewed the text of an addendum. Table~\ref{tab:sources} lists, for each result of this paper taken from the addenda, the folder, its label there, the kind of proof, and the review batches recorded in that folder.

\begin{table}[p]
\small\setlength{\tabcolsep}{3pt}
\caption{Sources of the results taken from the addenda (Sections~\ref{sec:setting}--\ref{sec:exact} and the cited items of Sections~\ref{sec:proofs}--\ref{sec:remarks}). The new results of Sections~\ref{sec:sphere}--\ref{sec:proofs} are in Table~\ref{tab:checks}.}\label{tab:sources}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.19\linewidth}>{\raggedright\arraybackslash}p{0.33\linewidth}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.225\linewidth}}
\toprule
Here & Folder, label & Proof & Reviews\\
\midrule
Thm~\ref{thm:linking} & \texttt{n4-linking}, Thm L; Paper~1 Thm 6.1 & by hand; proof written out in \S\ref{sec:linking} & cold review in folder (of Thm L)\\
Prop~\ref{prop:linkingform} & \texttt{n4-two-polygon-bound}, \S1 & by hand & batch 52\\
Lem~\ref{lem:fold}, \ref{lem:edge}, \ref{lem:king}; Thm~\ref{thm:samesign} & \texttt{n4-same-sign}, 20.1--20.4 & by hand & four cold reviews in folder\\
Lem~\ref{lem:removal}; Cor~\ref{cor:removal} & \texttt{n4-two-removal}, Lemma A and Corollary (\S2); \texttt{n4-max-degree-V17-V19}, \S4, remark 2 & by hand & cold review in folder; batch 46\\
Thm~\ref{thm:lower} & Paper~1 Thm 5.2; \texttt{n4-same-sign}, Prop.~20.5 & by hand; sign formula \eqref{eq:thmCsign} observed here & cold reviews in \texttt{n4-same-sign}; odd-$V$ construction: review in \texttt{n4-bounds}\\
Rem~\ref{rem:moment} & \texttt{n4-max-degree-V17-V19}, \S1; its batch-46 review report (\texttt{referee/REPORT.md}), \S\S C3, C5 & by hand (direct count, every $V$); exact computation, $V\le23$ & batch 46 (count re-derived without code; three methods, $V\le22$)\\
Rem~\ref{rem:rigid} & \texttt{n4-max-degree-V17-V19}, \S4, remark 3 & SAT enumeration, DRAT; ``checked, not used'' & batch 46\\
Thm~\ref{thm:exact}, $V\le15,17,19$; Prop~\ref{prop:soundness} & \texttt{n4-max-degree-V17-V19}, 39.1, \S2 & SAT, DRAT checked & batch 46 (referee's own DRAT proofs), 47\\
Thm~\ref{thm:exact}, $V=16,21$ & \texttt{n4-max-degree-V16-V21}, 40.1 & SAT, 16 cubes each, DRAT checked, not kept & batches 48, 55, 57\\
Cor~\ref{cor:open18} & derived here (from Cor~\ref{cor:removal}, Thm~\ref{thm:exact}) & by hand & none filed (derived here)\\
Prop~\ref{prop:sharp} & \texttt{n4-small-polygon-linking}, 42.1 (the step to $\Sph$ derived here) & by hand & batch 62\\
Rem~\ref{rem:stickroute} & \texttt{n4-stick-link-quarter}, 43.1, 43.5 & by hand & batches 65, 66 (write-up review); literature check in folder\\
\S\ref{ssec:otherroutes}: Theorem 41.1, Prop.~41.3, known cases of $(B)$ & \texttt{n4-two-polygon-bound}, 41.1, 41.3; \texttt{n4-linking-bounds}; \texttt{n4-pentagon-chain}; \texttt{n4-small-polygon-linking}, 42.6 & by hand and SAT (DRAT where stated) & batches 51, 52, 58 (write-up review); cold reviews in folders; batches 53--55, 61--64\\
\S\ref{ssec:history}: earlier constants; $(P)$ false & \texttt{n4-pentagon-blocks}, \texttt{n4-heptagon-blocks}, \texttt{n4-heptagon-rate}, \texttt{n4-self-lune-9-64}, \texttt{n4-skip-planes-23-168}, \texttt{n4-balanced-tilt}; \texttt{n4-page-inequality}, 47.15 & by hand and SAT, as in the folders & cold reviews in folders; $(P)$: batches 83, 84 (write-up review)\\
\S\ref{ssec:open}, item 3 & \texttt{n4-records}, \S\S1--2 & explicit maps; exact & cold review in folder\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducing the certificates}
The SAT formulas of Section~\ref{sec:exact} are rebuilt by \texttt{prove.sh} and \texttt{build.sh} in the two folders (CaDiCaL 2.1.3 \cite{cadical2024}, \texttt{drat-trim} \cite{drattrim2014}, PySAT \cite{pysat2018}, version 1.9.dev27); their SHA-256 sums are listed there, and every formula and cube rebuilds byte for byte. The proof of Theorem~\ref{thm:main} needs no computer; the enumeration of Remark~\ref{rem:enum} is a confirmation.

\clearpage
\section{How the main theorem was checked}\label{app:checks}

Theorem~\ref{thm:main}, Theorem~\ref{thm:Z}, Lemma~\ref{lem:identity}, Proposition~\ref{prop:twotriple}, Corollary~\ref{cor:main} and their consequences in Section~\ref{sec:proofs} are not taken from the addenda. All checks below were made by AI agents (Claude); no human has read the proof. Records are named below by their numbers in the author's records, which are not yet public: B117--B120 are the four reviews of the proof described below; P642 is the corrected proof text of the fourth of them (B120), which is transcribed in Sections~\ref{sec:sphere}--\ref{sec:proofs}; P645 is the record that summarises the Lean formalisation; and P646 is the coordinating session's check of the text of this paper.

\emph{Who made the checks.} Besides the reviewers, three AI sessions are named below. The \emph{coordinating session} (the coordinating AI session) ran the search for the proof, through prover agents that it started; compiled the proof text, in its final form from the reviewers' corrected text (below); and produced the Lean code. It also started the four reviews B117--B120: each reviewer was a separate AI agent with its own context and folder, to which the coordinating session gave the texts and for which it wrote the instructions. It later made the check P646 of the text of this paper. The \emph{project's main session}, another AI session, separate from the coordinating session, made the check of the first complete text in the fifth row of Table~\ref{tab:checks}. The \emph{drafting session}, a further AI session, wrote this paper, checked the proof text while transcribing it, and started and briefed the AI reviewers of the text of this paper. So the reviews B117--B120 are separate from one another, but none of them is independent of the session that ran the search for the proof; and P646 is a check by the coordinating AI session, which compiled the proof text and produced the Lean code, so it is not independent either. The \emph{Fable reading} was made by a further AI agent (Claude, Fable 5.2), given by the author a package and a written brief prepared on the drafting side; the passages changed after it were then read by one more AI reviewer. Both are described below.

Each review was made by a reviewer who had not seen the others' reports. The four reviews B117--B120 read the text under review and wrote their own code; those of the second to fourth rows of Table~\ref{tab:checks} also read the public addenda. The reviews of the second and third rows also read the program of the first complete text, the former only after writing its own code. The reports of the second and third rows state that their code used exact integer or rational arithmetic, and that of the fourth row that its checks of the surfaces of Theorem~\ref{thm:Z}, of the identities and of the inequalities on $60$ pairs did; the check in the second row that all $3{,}840$ sign maps occur for real vectors was by sampling. The report of the first row was not among the records used for this paper; what is said here about it follows the reading of that report in the check P646, according to which its code used exact integers. The records of the reviews are kept by the author and are not yet public; Table~\ref{tab:checks} lists them.

The order of events was as follows. Two reviews (the second and third rows of Table~\ref{tab:checks}) checked the first complete text, which proves the case $P=Q$, $|\lk(G,-G)|\le V^2/4$, with the finite inequality checked by computer over all $3{,}840$ sign patterns. Both noticed that the argument gives the two-polygon bound. During the second of these reviews the reviewer rewrote the proof: the two-polygon statement, the doubling reduction of Section~\ref{ssec:mainproof} and the hand proof of Proposition~\ref{prop:twotriple} were written then. That text was checked line by line by one further review (fourth row), which made ten corrections; its corrected text is the one transcribed in Sections~\ref{sec:sphere}--\ref{sec:proofs}, with the changes of notation listed there. No cold review checked that corrected text before the reviews of the text of this paper (the row ``Reviews of this text'' of Table~\ref{tab:checks}). Theorem~\ref{thm:Z} alone had its own review (first row), of its first text. According to P646, that review passed the text with four text corrections, Z1 to Z4, of which Z1 asked that any four of the spheres be independent and Z2 that $Q$ be moved off the auxiliary lines. The hypothesis $\det(p,q,y_i,y_{i+1})\ne0$ was added later, at the request of the reviews of the second and third rows, which also asked for further details of the tilting step.

{\footnotesize
\setlength{\LTcapwidth}{\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.15\linewidth}>{\raggedright\arraybackslash}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.16\linewidth}>{\raggedright\arraybackslash}p{0.39\linewidth}}
\caption{Checks of the main theorem. All entries were made by AI agents (Claude). B117--B120 are the batch numbers of the reviews in the author's records (not yet public); each reviewer was a separate AI agent with its own context, started and briefed by the coordinating session (the AI session that ran the search for the proof, compiled the proof text and produced the Lean code). Of the rows after B120, the reviews of the text of this paper were, by most of their reports, cold reviews of that text (some of these reviewers were also given the records of the proof); the other rows are not cold reviews: a check by the project's main session; a re-derivation by the coordinating session, recorded with the corrected text; a check by the drafting session; the check P646 by the coordinating session; the Fable reading; the review of the passages changed after it; and the Lean formalisation, also by the coordinating session, with its rebuild by a further AI agent started by the drafting session. Each is described only as its record describes it.}\label{tab:checks}\\
\toprule
Check & Text checked & Verdict & What was checked\\
\midrule
\endfirsthead
\multicolumn{4}{l}{\emph{Table~\ref{tab:checks}, continued}}\\
\toprule
Check & Text checked & Verdict & What was checked\\
\midrule
\endhead
\bottomrule
\endlastfoot
B117 (cold review; described as in P646, report not among the records used here) & Theorem~\ref{thm:Z} (first text, without $\det(p,q,y_i,y_{i+1})\ne0$) & PASS (text corrections Z1--Z4) & filling, averaging, sign split and tilting re-derived; own exact integer code; the inequality decided for all closed $Q$ at once for $3{,}780$ choices of $(B,M_i)$, together with a companion inequality (weights of positive and negative crossings exchanged, for a related polygon, in P646's words the polygon with alternate vertices reversed): $0$ violations, opposite convention fails on $272$ (not said for which of the two forms); climbs of about $9{,}200$ evaluations; $1{,}280$ degenerate choices; averaged filling checked for up to $512$ sign choices, range exactly $[-\frac12,1]$ at positive crossings; asked for independence of any four spheres (Z1) and for $Q$ to be moved off the auxiliary lines (Z2); its other items concern texts not used here\\
B118 (cold review) & first complete text (case $P=Q$; finite inequality by enumeration), with Theorem~\ref{thm:Z} & PASS WITH CORRECTIONS & every step checked (the chain identity of Theorem~\ref{thm:Z}, the bookkeeping of the identity, the sign convention and the homotopy of the reduction to general position re-derived); one sign slip in an inline expression in the prose found; exact chain identity of Theorem~\ref{thm:Z} on $259$ cases; enumeration $3{,}840$ sign maps, maximum $4$ ($92$ times), all realisable (sampling), controls; crossing ends $\pm1$ attained; swapped-convention test on $1{,}500$ pairs; end-to-end tests on $2\times850$ and $1{,}919$ pairs, $V\le40$, $0$ failures; noticed the two-polygon bound\\
B119 (cold review, separate) & the same text (B117, B118 not read) & PASS WITH CORRECTIONS & the same sign slip found; missing genericity steps supplied; own rewritten proof, in the two-polygon form, with the hand proof of Proposition~\ref{prop:twotriple}; enumeration ($3{,}840$ and $6{,}528$, maximum $4$; decoupling over $512$ matrices); controls ($\varphi$ removed, signs swapped: $5$); $2{,}060$ pairs, $0$ failures; Theorem~\ref{thm:Z} crossing by crossing on $150$ cases (range $[-\frac12,1]$ at positive crossings); hypotheses of Theorem~\ref{thm:linking}\\
B120 (cold review) & B119's rewrite, line by line & PASS WITH CORRECTIONS (10 corrections) & every line, every boundary term and every case; enumeration ($6{,}528$/$116$; $3{,}840$/$92$); surfaces of Theorem~\ref{thm:Z} built for $60$ cases; $500$ pairs with $L\ne L'$ ($0$ violations; largest ratio $0.8964$), four larger pairs; $|\deg|=|\lk|/2$ on $60$ maps, $V=5..12$; its corrected text is the one transcribed here\\
Check by the project's main session (another AI session; not a cold review) & first complete text & no gap found & Theorem~\ref{thm:Z} with the sign split, and the other steps, checked by reading, except the lune boundary in the identity, checked by computer only; new code: enumeration $3{,}840$/$92$ (sign maps built as duals of rank~$2$); $2{,}800$ pairs, $V=6..16$, $0$ failures; record polygons, $V=8..24$; sign-convention control on $300$ pairs and $250$ pairs (below)\\
Re-derivation by the coordinating session, recorded with the corrected text (not a cold review) & the two-polygon text with the hand proof (according to P646; the record itself does not name the text) & not stated separately & every step re-derived without code; the finite table re-run with its own code ($6{,}528$ cases, maximum $4$; according to P646 the program uses the printed table (F0)--(F3) and only (R), (R$'$)); according to P646 the same session also checked the first complete text with its own enumeration ($3{,}840$/$92$)\\
Drafting session's check (a different AI session; not a cold review) & the corrected text, while it was transcribed for this paper & no wrong sign, case or hypothesis found & every step checked by reading; enumeration re-run with separate code ($3{,}840$/$92$; $6{,}528$/$116$); controls ($\varphi$ removed, signs swapped: $5$); decoupling over $512$ matrices confirmed; later, the example of Remark~\ref{rem:signcontrol} recomputed with separate exact code ($\sum N_i^+=10$, $\sum N_i^-=0$, $\lk=6$ by two exact methods and Gauss's integral); after the Fable reading, the pair of Example~\ref{ex:star} recomputed with separate exact code ($\lk=-(n-1)$ for every odd $n$ from $3$ to $21$, by cones over $Q$ and over $P$, by winding numbers, and on $\Sph$ by the cone formula)\\
Reviews of this text (AI reviewers started and briefed by the drafting session) & this paper; Sections~\ref{sec:sphere}--\ref{sec:proofs} step by step & proof PASS (rounds 1, 2); round~3: no critical or major finding & round~1, three reviewers: proof re-derived and compared with the reviewed text, own exact code, PASS; two others found exposition and record problems, fixed. Round~2: proof PASS again (all four ends attained); record corrections, fixed. Round~3 (two reviewers: whole paper and citations/record): no critical or major finding; $16$ wording points, fixed\\
P646: check by the coordinating AI session (the session that ran the search for the proof, compiled the proof text and produced the Lean code; not independent) & this paper (version of 2026-12-23), against the corrected text and the Lean statements & mathematics passes; three statements about the checks wrong or misleading (corrected here) & Section~\ref{ssec:checked} and the statements below compared with \texttt{Final.lean}: match; Sections~\ref{sec:sphere}--\ref{sec:proofs} read line by line against the corrected text and compared by program: no sign, case, hypothesis or constant differs; new exact code: the formulas as printed on $150$ pairs, lengths $5$ to $11$, $0$ failures; table (F0)--(F3) re-run with the old program ($6{,}528$, maximum $4$, $116$ times; decoupled maximum $4$; controls $5$); sign of Proposition~\ref{prop:linkingform} and both formal sums on $400$ pairs and $150$ maps; the circulation argument of Section~\ref{ssec:otherroutes} checked by reading and on $300$ random circulations: correct; read the report of B117 (first row); found the example of Remark~\ref{rem:signcontrol}\\
Fable reading (AI agent, Claude, Fable 5.2; earlier review reports withheld; not a cold review of the present text) & this paper, version of 2026-12-23 before the corrections described below, with P642 and the Lean summary P645 & Sections~\ref{sec:sphere}--\ref{sec:proofs}: no gap, no wrong sign; one major point (framing) and eight minor points, none a mathematical error & Sections~\ref{sec:sphere}--\ref{sec:proofs} re-derived on paper before Appendix~\ref{app:checks} was read; own exact code: Hopf link $\lk=+1$; enumeration $3{,}840$/$92$ and $6{,}528$/$116$, controls $5$; $4{,}000$ real six-tuples, geometric $f$ against the sign rules, $0$ disagreements; $400$ pairs, $L,L'=5..11$, identity, Theorem~\ref{thm:Z} as applied, $\sum f=S+Z$, main bound, $0$ failures; perturbed alternating moment polygons $V=5..14$, $\lk=2D(V)$; $60$ doubled small polygons and $40$ hill-climbed pairs, $0$ failures (best ratio $0.444$) (these results from two cells that ended with an error after printing them); Theorem~\ref{thm:Z} with the filling of its proof on $300$ cases, all four ends; $6{,}000$ cases without filling; example of Remark~\ref{rem:signcontrol}; $300$ vertex maps, $2\deg=\lk(G,-G)$; quadrilateral against star polygon, $\lk=n-1$ (details below)\\
Review of the changed passages (a fresh AI reviewer, Claude, started on the drafting side; not a review of the whole text) & the passages changed after the Fable reading: the proof of Theorem~\ref{thm:linking}, Example~\ref{ex:star}, the framing, and the other changes of that round & no critical or major point; nine wording points, fixed & new proof of Theorem~\ref{thm:linking} re-derived step by step; own exact code: Hopf link; $120$ random vertex maps, $V=5..12$, $77$ of them with a vanishing non-facet minor, and $28$ near-extremal ones, $V=7..13$: $\deg=n_0(u)$, $\lk(\Gamma,-\Gamma)=2\deg$ and the chain of the proof, $0$ failures; alternating moment maps $V=5..13$; Example~\ref{ex:star} recomputed for every odd $n$ from $3$ to $21$; the $12$-vertex system of Section~\ref{ssec:results} recomputed (hull, $48$ facets, vertex map of degree $11$ in absolute value); Corollary~\ref{cor:main}(b) and Remark~\ref{rem:signcontrol} checked; Sections~\ref{sec:sphere}--\ref{sec:proofs} not re-reviewed otherwise\\
Lean~4 formalisation (by the coordinating session) & the two combinatorial inequalities (below) & both proved & as reported by the session that produced it: Lean~4.37.1, Mathlib, ${\approx}2{,}100$ lines, no \texttt{sorry}, standard axioms, rebuilt and replayed with \texttt{leanchecker}; statements compared with this paper (P646); public \cite{bearlean}; statements not read by a human\\
Rebuild of the Lean formalisation (an AI agent, Claude, started by the drafting session; not the session that wrote the code) & the Lean project as copied from the author's machine, files checked against its list of SHA-256 sums & builds; only the standard axioms; both kernel replays pass; statements match & clean build from scratch (Lean~4.37.1, Mathlib v4.37.1 built from source, no downloaded binaries); \texttt{\#print axioms} for the three final theorems: \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}; replay with \texttt{leanchecker} (each module, and the whole closure into an empty environment) and with the separate checker \texttt{nanoda} ($27{,}925$ declarations, no errors); own search of the source for \texttt{sorry}, \texttt{native\_decide}, axioms and unsafe code: none; definitions and statements compared with this appendix: match; hypotheses shown satisfiable on small examples\\
Human reader & --- & none yet & ---\\
\end{longtable}}

\emph{The sign-convention control.} In the check by the project's main session, the whole test suite was run once with the positive/negative convention of Theorem~\ref{thm:Z} deliberately swapped; it also passed on all $300$ random pairs (and on $1{,}500$ pairs in one of the reviews of the first complete text). So random tests of the inequalities did not detect a sign slip there, while Proposition~\ref{prop:twotriple} fails with the swapped convention. A search that decides the inequality for all closed $Q$ at once does detect it (hill climbs over $Q$ in one review of the first complete text did not): according to P646, B117 decided the inequality, with its companion form (first row of Table~\ref{tab:checks}), for all closed $Q$ at once for $3{,}780$ choices of $B$ and the spheres, and the opposite convention failed on $272$ of them, and P646's own search, for the form of Theorem~\ref{thm:Z} alone, found $216$ failures of the opposite convention, and none of Theorem~\ref{thm:Z}, among $2{,}145$ further choices; the explicit example of Remark~\ref{rem:signcontrol} was found in that check and was recomputed by the drafting session with separate exact code. The convention was also tested through the averaged formula itself: on $250$ polygon pairs with random great spheres through the edges ($4{,}806$ crossings), $\lk(Q,B+\iota B)$ equals the sum of the crossing contributions in every case, and with the convention used here positive crossings contribute between $-\frac12$ and $1$ and negative ones between $-1$ and $\frac12$ (as step~(f) of the proof of Theorem~\ref{thm:Z} implies), all four ends attained. Both reviews of the first complete text made the same check (one of them on $150$ cases); one reports the ends $1$ (positive) and $-1$ (negative) attained, the other the range $[-\frac12,1]$ at positive crossings. A review of the text of this paper found all four ends attained, and so did the Fable reading (below), on $300$ cases with the filling of the proof built explicitly; that reading also confirmed that $6{,}000$ random cases do not see the swap, and reproduced the example of Remark~\ref{rem:signcontrol}. The inequality of Theorem~\ref{thm:Z} has much slack on random polygons, but a search comes closer to equality: according to P646, the search of B117 reached, for a $7$-gon (in the form of Theorem~\ref{thm:Z} or its companion), a ratio of about $0.78$ between $\lk$ and the number of crossings; since the number of crossings is at least the bound, $\lk$ reached at least $0.78$ of the bound there.

\emph{The Fable reading.} After P646 and the corrections that followed it, one further AI agent (Claude, Fable 5.2) read the version of 2026-12-23. It was given by the author a package prepared by the drafting session: the draft (as PDF, with and without its editorial notes, and its \TeX{} source), the reviewed proof text P642, the summary P645 of the Lean formalisation (not the code), and a brief asking it to look for a gap or a wrong sign in Sections~\ref{sec:sphere}--\ref{sec:proofs}, to check that the abstract and introduction claim no more than is proved, and that the account of the checks is not overstated; the earlier review reports were withheld, and it was asked to read the proof before this appendix. It re-derived Sections~\ref{sec:sphere}--\ref{sec:proofs} on paper (every boundary formula, every sign and every case of Proposition~\ref{prop:twotriple}) and found no gap and no wrong sign; it found one major point of framing (that only the cyclic family is settled; now after Theorem~\ref{thm:B}, in the abstract and in Section~\ref{sec:proofs}) and eight minor points (among them the written-out proof of Theorem~\ref{thm:linking}, the explicit pair of Example~\ref{ex:star}, the wording ``cannot be lowered'', ``posted'' for the addenda, and the order of this account). Its own exact tests, in integer and rational arithmetic, written from the definitions of the paper, are in a notebook kept by the author. Four of its seven cells completed: (i) the Hopf link ($\lk=+1$, symmetric), the enumeration for Proposition~\ref{prop:twotriple} ($3{,}840$ sign maps, maximum $4$, attained $92$ times; with (R), (R$'$) only, $6{,}528$ and $116$; both controls $5$) and $4{,}000$ random real six-tuples with the geometric $f$ equal to the sign-rule $f$; (ii) $400$ random pairs with $L,L'=5,\dots,11$ ($0$ failures of Lemma~\ref{lem:identity}, of Theorem~\ref{thm:Z} as applied, of $\sum f=S+Z$ and of the main bound); (iii) Theorem~\ref{thm:Z} on $300$ random cases with the filling of its proof built explicitly (boundary, intersection number, sum of the mean contributions and inequality correct in all; mean contributions multiples of $\frac14$ in $[-\frac12,1]$ and $[-1,\frac12]$, all ends attained), on $6{,}000$ cases without the filling (the swapped version also holds there), and the example of Remark~\ref{rem:signcontrol} (reproduced, the swapped bound fails); and (iv) $300$ random vertex maps on $C(V,4)$, $V=5,\dots,12$ (count independent of $u$, $2\deg=\lk(G,-G)$ with sign, $|\deg|\le V^2/8$), the alternating moment maps ($\deg=D(V)$, $V=5,\dots,12$) and a quadrilateral against the star polygon ($\lk=n-1$ for $n=3,5,7,9,11,21$). Three cells ended with an error or were stopped after printing their results: (v) two perturbed copies of the alternating moment polygon, $V=5,\dots,14$ ($\lk=2D(V)$, all checks pass, largest pair value $4$) and $60$ doubled triangles and quadrilaterals ($0$ failures), then an error; (vi) $40$ hill-climbed pairs ($0$ failures, best ratio $4|\lk|/LL'=0.444$), then an error; and (vii) a search for a quadrilateral and an $n$-gon with $\lk=n-1$ for even $n$, found for $n=4$ and $6$ and then stopped. (The notebook also records that one further cell ran, failed and is not kept.) It made no search that decides Theorem~\ref{thm:Z} for all $Q$ at once, and could not check the Lean code, the earlier review reports, the addenda, Paper~1 or Bihan's reduction. The text was changed afterwards (the proof of Theorem~\ref{thm:linking} written out, the framing, Example~\ref{ex:star}, and the minor points); the changes are listed in the author's records. The pair of Example~\ref{ex:star} was then recomputed by the drafting session with separate exact code (Table~\ref{tab:checks}).

\emph{The review of the changed passages.} The passages changed after the Fable reading (the new proof of Theorem~\ref{thm:linking}, Example~\ref{ex:star}, the framing paragraphs, and the other changes of that round) were then read by one further fresh AI reviewer (Claude), started and briefed on the drafting side, so not independent of it. It re-derived the new proof of Theorem~\ref{thm:linking} by hand and tested it with its own exact code, recomputed Example~\ref{ex:star} and the framing figures with its own code, and found no error, and no critical or major point, but nine wording points, which were then fixed (among them that the value of Example~\ref{ex:star} does not drop as soon as $\delta$ passes $\sin(\pi/2n)$, which was confirmed on the drafting side with separate exact code before the rewording, and that the sentence on the degree $11$ of Section~\ref{ssec:results} rests on Bihan's formula). It did not re-review Sections~\ref{sec:sphere}--\ref{sec:proofs} beyond Corollary~\ref{cor:main}(b) and Remark~\ref{rem:signcontrol}, and did not read Paper~1, Bihan's papers or the Lean code. By its own account, it opened the drafting side's list of the changes made in that round, which its brief asked it not to read, before writing its report; it states that its re-derivations and code do not depend on it.

\emph{Corrections made by the reviews.} The reviews found no gap in the argument. Their corrections are to the exposition and to stated hypotheses and genericity steps; none changes the argument. One is a sign slip in an inline expression in the explanatory prose, not in any displayed formula or step that the proof uses: one sentence of the first complete text gave the boundary of the lunes with the wrong sign, next to the correct displayed formula. Two add a missing hypothesis or justification: the hypothesis $\det(p,q,y_i,y_{i+1})\ne0$ of Theorem~\ref{thm:Z} with the small move of $Q$ off the edge circles (B118, B119); and the justification of the tilting step of Theorem~\ref{thm:Z}(a), which was already in the first text, and of its use for odd $L'$, where the corner spheres are not in general position: that the tilt keeps the split into positive and negative crossings, why suitable tilts exist, and that it makes any four of the spheres independent (the independence of the triples of step~(c)) and keeps $Q$ off the auxiliary arcs (the last two asked for by B117, as Z1 and Z2 according to P646, and again by B118). The others are expository: the dictionary between corners and spheres; the removal of remnants of an earlier normalisation; the reference to consequence~\ref{cons:i}; the explicit statement that Corollary~\ref{cor:main}(b) quotes Theorem~\ref{thm:linking}. Each is present in the corrected text and hence here.

\emph{The Lean formalisation.} It was produced by the coordinating session; the code is public \cite{bearlean}. As reported by that session, the formalisation (Lean~4.37.1 with Mathlib; about $2{,}100$ lines, no \texttt{sorry}, no \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; rebuilt from scratch and replayed with Lean's separate kernel checker \texttt{leanchecker}, both run by the same session) proves the following two inequalities. For $a,b,c,d,z\in\R^4$ put $\operatorname{cov}(a,b,c,d;z)=\sgn\det(a,b,c,d)$ if $z$ is a combination of $a,b,c,d$ with all four coefficients strictly positive, and $0$ otherwise. For closed polygons $(a_i)$, $(b_j)$ with $L,L'\ge3$ vertices and for $C_0,\dots,C_{V-1}$ with $V\ge5$ (indices cyclic),
\[
4\,\Big|\sum_{i,j}\operatorname{cov}(a_i,a_{i+1},b_j,b_{j+1};z)\Big|\le LL',\qquad 8\,\Big|\sum_{0\le j<i\le V-1}\operatorname{cov}(C_i,C_{i+1},C_j,C_{j+1};z)\Big|\le V^2 ,
\]
in the second sum with $i,j$ the residues $0,\dots,V-1$ and $C_{i+1}$, $C_{j+1}$ taken mod $V$; the first whenever the five $4\times4$ determinants formed from $a_i,a_{i+1},b_j,b_{j+1},z$ are nonzero for every pair $(i,j)$, the second whenever the facet minors are nonzero and $z$ lies in the span of no three vertices of a facet. These are \texttt{linking\_bound} and \texttt{degree\_bound\_once} in \texttt{Final.lean}; their definitions and statements (about $40$ lines) were compared with these statements (then printed in Section~\ref{ssec:checked}) by the same session (P646), which found that they match. The project was then rebuilt by a further AI agent (Claude), started by the drafting session, from the files as copied from the author's machine (each checked against the project's list of SHA-256 sums; the public copy \cite{bearlean} has the same files, byte for byte): Lean~4.37.1, with Mathlib at its v4.37.1 tag built from source rather than downloaded. The build succeeded; \texttt{\#print axioms} gives only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} for \texttt{linking\_bound}, \texttt{degree\_bound\_once} and \texttt{degree\_bound} (the version in which every facet is counted twice, from which \texttt{degree\_bound\_once} is derived); the proof terms were replayed by \texttt{leanchecker}, module by module and into an empty environment, and by the separate checker \texttt{nanoda}, without error; a search of the source found no \texttt{sorry}, \texttt{native\_decide}, axiom declaration or unsafe code; and that agent compared the definitions and statements with the statements above and found that they match, and checked on small examples that the hypotheses can hold. The definitions and statements have not been read by a human.

The second sum is exactly the count $n_0(z)$ of \eqref{eq:n0} for the facets $F_{ij}$ of $C(V,4)$, by \eqref{eq:facetsign} (pairs of adjacent edges give determinant $0$, and \eqref{eq:facetsign} is a statement about orientations that needs only the facet minors), and the hypothesis on $z$ makes $z$ a regular value. So, given \eqref{eq:n0} and \eqref{eq:facetsign}, the second inequality is Corollary~\ref{cor:main}(b) itself, after rounding to an integer, with no reduction to general position; Theorem~\ref{thm:linking} is not needed for this, only to read the second sum as $\frac12\lk(\Gamma,-\Gamma)$. The first sum is the cone formula for $\lk(P,-Q)$ (Proposition~\ref{prop:linkingform} with $u=z$; its proof uses only these determinant conditions). Not formalised are: that the first sum is $\lk(P,-Q)$ (Proposition~\ref{prop:linkingform}) and that the second is $\deg$ (\eqref{eq:n0} and \eqref{eq:facetsign}); the small motion of Section~\ref{ssec:mainproof} for the linking number, which brings two polygons satisfying the hypotheses of Theorem~\ref{thm:main} into the position assumed by the first inequality, with the invariance of $\lk$ (the doubling of Section~\ref{ssec:mainproof} is not needed, since the formal statement allows $L,L'\ge3$; according to P646 a doubling and a small motion of the counted sums are formalised in the proof itself); Bihan's reduction (Proposition~\ref{prop:bihan}); and the sharpness examples (Proposition~\ref{prop:sharp}). So the formalisation checks the combinatorial core statements, by its own formal proof (which, as reported, differs in details from Sections~\ref{sec:sphere}--\ref{sec:proofs}), not the theorem as a whole. As a floating-point sanity check, the producing session reports that on the known extremal polygons ($V=5,7,\dots,13$) the second sum is $(V-1)(V-3)/8=D(V)$ for every $z$ tried.

\clearpage
\section{Labels in the addenda}\label{app:labels}
For readers comparing with \cite{bearrepo}: several labels there are reused for different statements in different folders (for instance ``Theorem~S'' in \texttt{n4-depth-law}, \texttt{n4-gadgets-and-saturation} and \texttt{n4-balanced-tilt}, ``Theorem~C'' in \texttt{n4-bounds} and \texttt{n4-neighbourly}). This paper always names the folder together with the label.